\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{navy}{HTML}{123D62}
\definecolor{teal}{HTML}{006556}
\definecolor{earth}{HTML}{9E481C}
\usepackage[colorlinks,allcolors=navy]{hyperref}
\hypersetup{pdftitle={How Many Queries Recover a Set of Rankings?},
 pdfauthor={Ryan Saklad}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\F}{\mathbb F}
\newcommand{\res}[2]{#1|_{#2}}
\title{How Many Queries Recover a Set of Rankings?}
\author{Ryan Saklad}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A query puts at most $t$ pairwise comparisons to each of $k$ distinct rankings of $n$ names and returns the set of answer vectors that occur, without frequencies or identities. Mao and Wu asked how many adaptive queries recover the rankings. For known $k<n!$, write $h(k)=\max(\lfloor\log_2 k\rfloor+1,\lceil k/2\rceil)$. At every width $t\ge h(k)$ the optimal deterministic worst-case count is of order
\[
1+\frac{\log(1+n/k)}{\log(1+t/(kn))}.
\]
In particular, the order is $1+n\log(1+n/k)$ throughout $h(k)\le t\le k$. The least width permitting exact recovery is $\min(h(k),n-1)$. Eve (2026) established the large-$n$ threshold and the query order at that width for fixed $k$. We also determine the minimum worst-case number of missed rankings when $t\ge4$ and $k\le\lfloor(t+1)^2/2\rfloor+1$. For $k\le t^2/4$ a strategy using at most $8k\lceil n^2/t\rceil$ queries attains this minimum, missing fewer than $k/t$ rankings. The proof bounds from below the number of members shared by two sets that give the same replies. This overlap bound holds for any objects separated by binary tests.
\end{abstract}

\section{Replies that do not say who answered}
Each of $k$ people has a different ranking of the same $n$ names. We may put $t$ comparisons to all of them at once. For example, is $a$ above $b$, and is $c$ above $d$? The reply is the set of answer vectors that occur. It does not say how many people gave a vector, or who. How many queries of this kind, each chosen after seeing the earlier replies, recover all $k$ rankings? For one person this is sorting. With two people there is a new difficulty. Suppose that $(a,b)$ and $(c,d)$, asked separately, each receive both answers. The population may be $\{abcd,badc\}$ or $\{abdc,bacd\}$, and only a query that contains both pairs, in either orientation, tells which. So the replies to different queries have to be matched. Repeating an old comparison can link the replies, at the cost of one of the $t$ places.

For known $k<n!$ we determine the least number of queries up to constant factors over the following range of widths. Put $h(k)=\max(\lfloor\log_2k\rfloor+1,\lceil k/2\rceil)$, which is $\lceil k/2\rceil$ from $k=5$ on. For every $t$ from $h(k)$ to $k$, the number of queries that a deterministic strategy needs in the worst case is of order
\[
1+n\log(1+n/k)
\]
(Theorem~\ref{thm:cost}). For a bounded number of rankings this is $n\log n$, which Eve \cite[Theorem~C]{eve} proved at the least width for large $n$. For $k=n$ it is $n$. The number falls as $k$ grows because the queries widen with $k$. For $t>k$ the order is $1+\log(1+n/k)/\log(1+t/(kn))$ (Proposition~\ref{prop:wide}). Mao and Wu \cite{maowu} introduced these replies as a weak oracle in a noiseless model for learning mixtures of rankings. They recover the population from $O(kn^2)$ queries of $k+1$ comparisons, which is $O(n^3)$ for $k=n$, and ask for the optimal query complexity \cite[p.~2238]{maowu}.

Which populations do the replies fail to separate? Suppose that no query of $t$ comparisons tells two different populations apart, and let $m$ be the number of rankings that belong to exactly one of them. Then they share at least $1+m(t+1)-\binom{m+1}2$ rankings, and when $n\ge t+2$ this bound is attained exactly for $m\le t+2$ (Theorem~\ref{thm:overlap}). It holds for arbitrary binary tests that separate the objects, and for strings of length $t+1$ it is a known isoperimetric formula for the cube \cite{yangmeng}. The same way of splitting a population shows how many comparisons a query must contain for the replies to determine the population at all. The least number is $\min(h(k),n-1)$ for every $n$ (Theorem~\ref{thm:width}). Eve \cite[Theorem~C]{eve} established the threshold for sufficiently large $n$. If frequencies were reported, $\lfloor\log_2k\rfloor+1$ comparisons would be enough \cite{maowu}. Without them, queries much narrower than $k/2$ still suffice if a few errors are allowed. For $n\ge t+2$, $t\ge4$ and $k\le\lfloor(t+1)^2/2\rfloor+1$, the smallest worst-case number missed by an estimate of size $k$ is the largest integer $0\le r\le(t+1)/2$ with
\[
2r(t-r+1)+1\le k
\]
(Proposition~\ref{prop:boundary}). For even $t$ and $n\ge t+3$ this formula fails at the next size, and for odd $t\ge5$ it holds a little longer (Proposition~\ref{prop:beyond}). At width $\lceil2\sqrt k\,\rceil$ an explicit strategy misses fewer than $\sqrt k/2$ rankings. On large enough sets of names, a width of order $\sqrt k$ is necessary even to miss a vanishing fraction (Proposition~\ref{prop:most}).

The main step for the number of queries is to add new comparisons cheaply. Suppose we know the answer vectors of the population on a list of old comparisons. One way to attach a new answer to one of these vectors is to repeat enough old comparisons to tell the vector from the others. Those repetitions alone can use up all $t$ places. We show that a bounded number of queries nevertheless adds $t$ new comparisons for all vectors at once, with at most one vector left in doubt (Lemma~\ref{lem:batch}). A sorting procedure for one ranking can then be run on all rankings in parallel. For the lower bound we build populations from the lines of a finite plane. On these a query of $t$ comparisons has at most $2^t$ different replies, although a reply is a set of up to $k$ vectors (Section~\ref{sec:counting}). For wider queries the strategy first cuts all rankings by one common set of pivots (Section~\ref{sec:wide}).

\paragraph{The setting.}
Fix $n\ge2$ and let $\cR_n$ be the set of rankings of the names $1,\dots,n$, a ranking being a list of all the names from best to worst. A \emph{comparison} is a pair $(a,b)$ of distinct names. A ranking answers it by $1$ if it places $a$ above $b$ and by $0$ otherwise. For a set $S$ of comparisons, $\res rS\in\{0,1\}^S$ is the vector of answers of the ranking $r$. A \emph{population} is a nonempty set $A\subseteq\cR_n$, and its \emph{reply} to $S$ is the set $\res AS=\{\res rS:r\in A\}$. A \emph{query of width $t$} is a set of at most $t$ comparisons, so it is also a query of width $t+1$. Two populations are \emph{indistinguishable at width $t$}, written $A\approx_tB$, if they give the same reply to every query of width $t$. A class of populations is \emph{identified at width $t$} if no two of its members are indistinguishable at width $t$.

The population is fixed before the first query. A strategy chooses its queries one at a time and may use the earlier replies. It succeeds on a class if it determines every population of the class exactly. Since it sees nothing but replies, some strategy with queries of width $t$ succeeds on a class exactly when the class is identified at width $t$. We consider the class $\cA_k$ of populations of exactly $k$ rankings and the class $\cA_{\le K}$ of populations of at most $K$ rankings.

\begin{thm}[Width, extending {\cite[Theorem~C]{eve}} to every $n$]\label{thm:width}
Let $n\ge2$. Put $h(k)=\max(\lfloor\log_2k\rfloor+1,\lceil k/2\rceil)$ and $w(K)=\max(\lfloor\log_2K\rfloor+1,K-1)$.
\begin{enumerate}
\item For $1\le k<n!$, the least width at which $\cA_k$ is identified is $\min(h(k),n-1)$.
\item For $K\ge1$, the least width at which $\cA_{\le K}$ is identified is $\min(w(K),n-1)$.
\end{enumerate}
\end{thm}

Thus $h(k)=1,2,2,3$ for $k=1,2,3,4$ and $h(k)=\lceil k/2\rceil$ from $k=5$ on, while $w(K)=1,2$ for $K=1,2$ and $w(K)=K-1$ from $K=3$ on. The term $n-1$ appears because the $n-1$ comparisons of consecutive names of a ranking test whether that ranking is present.

The decoder of Eve \cite[Theorem~C, pp.~13--15]{eve} proves that $h(k)$ and $w(K)$ suffice for every $n$. We give a second proof by inequalities for the sizes of indistinguishable sets. The new range in the necessity statement comes from realizing the examples on fewer names. For $v=h(k)$ or $v=w(K)$ the construction in \cite{eve} uses $2v$ names. Here $v$ is necessary as soon as $n\ge v+1$, and $n-1$ is necessary for $n\le v$.

For an example take $k=5$ and $n=4$, where the least width is $3$. The populations
\[
A=\{abcd,\ bacd,\ acbd,\ badc,\ adbc\},\qquad
B=\{abdc,\ bacd,\ acbd,\ badc,\ adbc\}
\]
share four rankings. They give the same reply to every query of two comparisons. Indeed, $abcd$ differs from $bacd$ only in the comparison of $a$ with $b$, from $acbd$ only in that of $b$ with $c$, and from $abdc$ only in that of $c$ with $d$. Two comparisons omit one of these three, and the corresponding member of $B$ then answers exactly as $abcd$ does. In the same way $badc$, $adbc$ and $abcd$ stand in for $abdc$. Three comparisons separate the populations. Only $abcd$ ranks $a$ above $b$, $b$ above $c$ and $c$ above $d$.

For the number of queries, let $Q(\cA,t)$ be the least $q$ such that some deterministic strategy, using queries of width $t$, determines every population of the class $\cA$ after at most $q$ queries. It is infinite if $\cA$ is not identified at width $t$.

\begin{thm}[Number of queries]\label{thm:cost}
There are absolute constants $c,C>0$ with the following property. Let $n\ge2$ and $k\ge1$, and put $G=1+n\log_2(1+n/k)$. Let $(\cA,v)$ be $(\cA_{\le k},w(k))$ or, if $k<n!$, $(\cA_k,h(k))$.
\begin{enumerate}
\item For every $t\ge v$, $\;Q(\cA,t)\le C\,G$.
\item For every $t\le k$, $\;Q(\cA,t)\ge c\,G$.
\end{enumerate}
\end{thm}

Thus $Q(\cA,t)$ has order $G$ uniformly on $v\le t\le k$. For fixed $k$ and large $n$ this follows from \cite[Theorem~C]{eve} and its proof, which do not treat the joint dependence on $n$ and $k$. Here $v$ is the least width sufficient uniformly in $n$. When $n-1<v$, identification also holds at $n-1\le t<v$, where the upper bound in this theorem need not apply. Proposition~\ref{prop:wide} gives the order at the widths $t>k$. Within $v\le t\le k$ we recover the $n\log n$ of comparison sorting at $k=t=1$. The count falls to order $n$ at $k=n$ for $n\ge3$, is of order $n^2/k$ for $n\le k\le n^2$, and is bounded beyond.

\begin{rem}[Constants]\label{rem:constants}
The proofs give $C=5739$ and $c=1/20$. The strategy adds comparisons in batches of $t$. One batch costs at most $1913$ queries, and at most $3G$ batches are needed. The largest cost comes from cutting a list of comparisons into seven blocks and reading the replies on pairs of blocks within parts of the population (Lemma~\ref{lem:short}). For small widths a different procedure adds one comparison at a time. For example, at $k=10$ and $n=1000$ it adds $5$ comparisons with at most $t(k+1)=55$ queries. By~\eqref{eq:beta} it is enough to do this $16{,}484$ times, which gives at most $906{,}620$ queries of $5$ comparisons. For the same $k$ and $n$, \cite[Theorem~2.7]{maowu} allows $4{,}985{,}011$ queries of $11$ comparisons.
\end{rem}

The populations of the example above share all but one ranking on each side. The next theorem says how different two indistinguishable populations can be.

\begin{thm}[Common part]\label{thm:overlap}
Let $t\ge1$, let $A\ne B$ be populations with $A\approx_tB$, and let $m$ be the number of rankings that belong to exactly one of them.
\begin{enumerate}
\item[\textup{(a)}] $|A\cap B|\ge 1+m(t+1)-\binom{m+1}2$, and equality is impossible for $m\ge t+3$.
\item[\textup{(b)}] If $|A|=|B|=k$ and each contains $r$ rankings that the other lacks, then $k\ge 2r(t-r+1)+1$.
\item[\textup{(c)}] If $A\cap B=\varnothing$, then $|A|\ge2^t$ and $|B|\ge2^t$.
\end{enumerate}
For $n\ge t+2$ there are populations with equality in \textup{(a)} for every $1\le m\le t+2$, and for $1\le m\le t+1$ with any division of the $m$ rankings between $A$ and $B$. There are also populations with equality in \textup{(b)} for every $1\le r\le(t+1)/2$, and with equality in \textup{(c)}.
\end{thm}

For strings of length $t+1$ the bound (a) is known, and the bound (c) is known when the frequencies agree as well. Section~\ref{sec:apart} gives the references and the relation. At $m=t+2$ equality in (a) forces one of the two populations to contain exactly one of the $m$ rankings (Proposition~\ref{prop:beyond}). For $t\ge3$ the replies at width $t$ determine a population of known size $k\le2t$, by Theorem~\ref{thm:width}. For $t\ge4$ and $2t<k\le4t-4$ they still determine it up to the replacement of one ranking, and $4t-4$ cannot be raised when $n\ge t+2$ (Proposition~\ref{prop:boundary}). For $k\le t^2/4$ they determine it up to the replacement of fewer than $k/t$ rankings (Proposition~\ref{prop:most}).

\paragraph{The question of Mao and Wu.}
Mao and Wu \cite{maowu} study two oracles for a mixture of $k$ rankings. Their strong oracle returns the distribution of the answer vector of a query. Their weak oracle returns its support, as above. For the strong oracle they show that queries of $m^*_k=\lfloor\log_2k\rfloor+1$ comparisons suffice to recover the mixture with $O(kn^2)$ queries, and that fewer comparisons per query do not suffice when $n\ge2m^*_k$ \cite[Theorem~2.6]{maowu}. For the weak oracle an insertion procedure recovers a set of $k$ rankings from at most $1+\frac k2(n-1)(n-2)$ queries of $k+1$ comparisons \cite[Theorem~2.7]{maowu}. They note that they have no matching lower bound on the number of comparisons per query for the weak oracle and that the number of queries is not optimal even for one ranking, and they pose the optimal query complexity as an open problem \cite[p.~2238]{maowu}. They also remark that the two oracles are equivalent when the mixture has $k$ different rankings \cite[p.~2236]{maowu}. For queries of a fixed width this fails already with equal weights. At width $2$ the populations $A$ and $B$ above have the same weak replies, but the answers to $(a,b)$ and $(c,d)$ have different distributions.

For the weak oracle, Theorem~\ref{thm:cost} replaces $O(kn^2)$ by the order $1+n\log(1+n/k)$, which is optimal at every width from $h(k)$ to $k$, and Theorem~\ref{thm:width} replaces the sufficient width $k+1$ by the exact one. Their definition speaks of a set $\{\pi_1,\dots,\pi_k\}$ of $k$ permutations, and their procedure does not use that these are distinct. Our two classes cover both readings. The table compares the widths.
\begin{center}
\begin{tabular}{lcccccccccc}
\toprule
$k$&1&2&3&4&5&6&7&8&9&10\\
\midrule
with frequencies, $\lfloor\log_2k\rfloor+1$ \cite{maowu}&1&2&2&3&3&3&3&4&4&4\\
exactly $k$ rankings, $h(k)$&1&2&2&3&3&3&4&4&5&5\\
at most $k$ rankings, $w(k)$&1&2&2&3&4&5&6&7&8&9\\
earlier sufficient width, $k+1$ \cite{maowu}&2&3&4&5&6&7&8&9&10&11\\
\bottomrule
\end{tabular}
\end{center}
The entries are comparisons per query, for $n$ large enough that the term $n-1$ plays no role. The first row is exact by \cite[Theorem~2.6]{maowu}. The next two are due to Eve \cite[Theorem~C]{eve}. Theorem~\ref{thm:width} gives the cutoff for smaller $n$. The second row agrees with the first for $k\le6$ and for $k=8$, the third for $k\le4$, and both grow linearly afterwards.

\paragraph{The nearest earlier result.}
Eve \cite[Theorem~C]{eve} determined the least number of comparisons per query for all sufficiently large $n$. It is $\max(g,\lceil k/2\rceil)$ when the population is known to have exactly $k$ rankings and $\max(g,k-1)$ when $k$ is only an upper bound, where $g=\lfloor\log_2k\rfloor+1$. These are the values $h(k)$ and $w(k)$ of Theorem~\ref{thm:width}. The lower bounds in \cite{eve} read bits from disjoint pairs of names. The examples have the same structure as those of Propositions~\ref{prop:centres}, \ref{prop:parity} and~\ref{prop:cap}, using two neighbouring centres, parity classes and a centre with its neighbours, respectively. The step from two such centres to two sets of equal size also occurs in a proof of Chen and Hwang on pooling designs \cite[Theorem~2]{chenhwang}.

The polynomial-time decoder of \cite{eve} and the strategy of Section~\ref{sec:strategy} both exploit the possibility of leaving one pattern undecided. Section~\ref{sec:strategy} names the steps that they share. The decoder needs only separating binary tests and a procedure for finding one object. Our sufficiency proof gives separate size bounds for the two sets, even when they have different sizes (Lemma~\ref{lem:collision}). For the query bound the key is to add a whole batch of comparisons at bounded cost. For each fixed $k$, Eve obtains the order $n\log n$ of the number of adaptive queries at the least width, from at most $2k$ stages of $O(k^2+kn\log n)$ queries and the lower bound $\log_2(n!-k+1)/t$. Eve \cite[p.~24]{eve} lists the joint dependence on $n$ and $k$ as open. Theorem~\ref{thm:cost} gives this dependence up to constant factors at every width from $h(k)$ to $k$, and Proposition~\ref{prop:wide} at every larger width. Eve does not treat the least width at small $n$ or the common part of two indistinguishable populations.

\paragraph{Related notions.}
In the language of group testing \cite{chenhwang}, a population is a set of marked items among the $n!$ rankings, and a query of $t$ comparisons tests $2^t$ pools at once, one for each possible answer vector. Theorem~\ref{thm:width} says how many marked items this restricted family of pools can separate. The end of Section~\ref{sec:examples} relates it to the standard notions of that subject. For $t\ge1$ one can also read each ranking as a codeword with one coordinate for every query of width $t$ and the answer vector as its symbol. The replies to all queries are then the sets of symbols that the members of the population show in each coordinate, and $\cA_{\le K}$ is identified at width $t$ exactly when this code is $K$-separable in the sense of Cheng and Miao \cite[arXiv version, Definition~2]{blackburn}. The question there is how many codewords of a given length are possible.

A ranking outside a population whose answers to every $t$ comparisons are matched by some member is a $t$-limit of the population in the sense used for circuit lower bounds \cite[Definition~2.1]{hjp}. A set of strings contains all its $t$-limits exactly when it is $t$-decomposable as a relation, that is, the join of its projections on $t$ coordinates. For each fixed $t\ge3$ it is coNP-complete to decide this for a given set of binary strings \cite[Theorem~4.3]{gottlob}. Tate and Grochow \cite{tate} study algorithms for this problem. In secret sharing, weak privacy against any $t$ parties means that the sets of possible share vectors of any two secrets have the same projections on every $t$ coordinates \cite[Definition~3]{beimel}. The question there is how short the shares can be. The sizes of witness sets for binary vectors \cite{klrs,witness} are particularly relevant here. We use a bound on the sum of the witness sizes of a specified group of vectors, both to bound the overlap and to design queries.

\paragraph{Plan.}
Section~\ref{sec:collisions} proves that indistinguishable populations are large, which gives the sufficient widths. Section~\ref{sec:examples} constructs indistinguishable populations at every smaller width and proves Theorem~\ref{thm:width}. Section~\ref{sec:apart} proves Theorem~\ref{thm:overlap} and shows how much of a population narrower queries determine. Sections~\ref{sec:strategy} and~\ref{sec:counting} prove the two parts of Theorem~\ref{thm:cost}, and Section~\ref{sec:wide} treats wider queries. Section~\ref{sec:scope} discusses the sharpness of the bounds and the remaining questions.

\section{Populations with the same replies are large}\label{sec:collisions}
The upper bounds on the width use only that two different rankings differ in some comparison. We therefore work with a finite set $X$ of \emph{objects} and a set $I$ of \emph{tests}. Each object $x$ has a value $x(i)\in\{0,1\}$ on each test $i$, and two different objects differ on some test. For $S\subseteq I$ the \emph{word} $\res xS$ and the reply $\res AS$ of a set $A\subseteq X$ are defined as before, and $A\approx_tB$ means that $\res AS=\res BS$ for every set $S$ of at most $t$ tests. Here $A$ and $B$ may be empty, and the empty query tells whether a set is empty. An object $z$ is \emph{$t$-covered} by $B$ if for every set $S$ of at most $t$ tests some $y\in B$ has $\res yS=\res zS$. Thus $A\approx_tB$ if and only if every member of each set is $t$-covered by the other. We use two observations.
\begin{itemize}
\item[(O1)] If $z\notin B$ is $t$-covered by $B$, then $|B|\ge t+1$. Otherwise choose for each $y\in B$ a test on which $y$ and $z$ differ. These are at most $t$ tests, and no member of $B$ agrees with $z$ on all of them.
\item[(O2)] Let $A\approx_tB$ with $t\ge1$, let $i$ be a test and $b$ a value. The \emph{cells} $A_b=\{x\in A:x(i)=b\}$ and $B_b$ satisfy $A_b\approx_{t-1}B_b$, because the reply of $A_b$ to $S$ is read off from the reply of $A$ to $S\cup\{i\}$.
\end{itemize}

\begin{lem}[Collisions]\label{lem:collision}
Let $t\ge0$ and let $A\ne B$ satisfy $A\approx_tB$.
\begin{enumerate}
\item[\textup{(a)}] $|A|\ge t+1$ and $|B|\ge t+1$.
\item[\textup{(b)}] If neither set contains the other, then $|A|\ge2t$ and $|B|\ge2t$. For $t\ge3$ both sets have at least $2t+1$ members.
\item[\textup{(c)}] If $A\subset B$ and $|B\setminus A|\ge2$, then $|A|\ge2t$.
\end{enumerate}
\end{lem}
\begin{proof}
(a) Say $z\in A\setminus B$. Then $|B|\ge t+1$ by (O1). If $B\setminus A$ is nonempty, the same argument gives $|A|\ge t+1$. Otherwise $B\subset A$ and $|A|>|B|$.

(b) We may assume $t\ge1$. Take $x\in A\setminus B$ and $y\in B\setminus A$ and a test $i$ on which they differ, say $x(i)=0$ and $y(i)=1$. By (O2), $A_0\approx_{t-1}B_0$ and $A_1\approx_{t-1}B_1$. Since $x\in A_0\setminus B_0$ and $y\in B_1\setminus A_1$, part (a) at width $t-1$ shows that each of $A_0,B_0,A_1,B_1$ has at least $t$ members. Hence $|A|\ge2t$ and $|B|\ge2t$. Now let $t\ge3$ and suppose $|A|=2t$, so that $|A_0|=t$. If $A_0$ and $B_0$ were incomparable, the bound just proved, at width $t-1$, would give $|A_0|\ge2(t-1)>t$. So they are comparable. As $x\in A_0\setminus B_0$, we get $B_0\subset A_0$ and $|B_0|<t$, a contradiction. Thus $|A|\ge2t+1$, and $|B|\ge2t+1$ by symmetry.

(c) We may assume $t\ge1$. Take $y\ne y'$ in $B\setminus A$ and a test $i$ with $y(i)=0$ and $y'(i)=1$. Then $A_0\ne B_0$ and $A_1\ne B_1$, so $|A_0|\ge t$ and $|A_1|\ge t$ by (O2) and (a).
\end{proof}

\begin{cor}\label{cor:identified}
The class $\cA_k$ is identified at width $h(k)$, the class $\cA_{\le K}$ at width $w(K)$, and every class of populations at width $n-1$.
\end{cor}
\begin{proof}
Two different populations of the same size $k$ are incomparable. By Lemma~\ref{lem:collision}(b) they are distinguishable at width $t$ if $k<2t$, or if $k\le2t$ and $t\ge3$. The least such $t$ is $h(k)$. Two different populations of at most $K$ rankings are distinguishable at width $t$ if $K\le t$, by (a). They are also distinguishable if $K\le t+1$ and $t\ge2$. If they are incomparable, both have at least $2t\ge t+2$ members by (b), and if one contains the other, the larger has at least $t+2$ members by (a). The least such $t$ is $w(K)$. Finally, a ranking $z=(z_1,\dots,z_n)$ is the only one that answers $1$ to all of $(z_1,z_2),\dots,(z_{n-1},z_n)$. This query of $n-1$ comparisons tells whether $z$ belongs to the population.
\end{proof}

\begin{rem}\label{rem:two}
Parts (b) and (c) describe the ambiguity that is left when the size is not known. Let $t\ge3$. Two different sets of at most $2t$ objects with the same replies at width $t$ cannot be incomparable, and one cannot exceed the other by two objects. So one is the other plus a single object, and no three sets of at most $2t$ objects have pairwise the same replies. The strategy of Section~\ref{sec:strategy} accordingly carries one undecided word.
\end{rem}

\section{Indistinguishable populations at every smaller width}\label{sec:examples}
The three constructions of this section have the structure of the examples in \cite[Theorem~C]{eve}, which use $2t+2$ names for width $t$. Here $t+2$ names are enough.

Two rankings are \emph{neighbours} if one arises from the other by exchanging the names in two adjacent places. Neighbours give the same answer to every comparison except the comparison of the two exchanged names, in either order. When we count the comparisons in which two rankings differ, we do not distinguish $(a,b)$ from $(b,a)$.

\begin{prop}[Replacing one ranking]\label{prop:centres}
Let $1\le t\le n-2$ and $2t+1\le k<n!$. There are populations $A\ne B$ of size $k$ with $k-1$ common rankings and $A\approx_tB$.
\end{prop}
\begin{proof}
Let $P$ be a ranking and $Q$ the neighbour obtained by exchanging its last two names. For $1\le i\le t$ let $P_i$ and $Q_i$ arise from $P$ and $Q$ by exchanging the names in places $i$ and $i+1$. Since $t\le n-2$, these places do not include the last one. So every $P_i$ ends with the last name of $P$ and every $Q_i$ with the last name of $Q$, and the $2t+2$ rankings $P,Q,P_i,Q_i$ are distinct. Let $N=\{P_i,Q_i:1\le i\le t\}$, let $R$ be any set of $k-2t-1$ other rankings, and put $A=N\cup R\cup\{P\}$ and $B=N\cup R\cup\{Q\}$. The ranking $P_i$ differs from $P$ in a single comparison $c_i$, and $Q$ differs from $P$ in a single comparison $c$. The comparisons $c,c_1,\dots,c_t$ are distinct. A query of width $t$ omits one of them, and the corresponding ranking $P_i$ or $Q$ of $B$ answers the query exactly as $P$ does. So $P$ is $t$-covered by $B$. By the same argument $Q$ is $t$-covered by $A$. Hence $A\approx_tB$.
\end{proof}

The example after Theorem~\ref{thm:width} is the case $P=abcd$, $t=2$, $k=5$. For the two cases that Proposition~\ref{prop:centres} does not reach we read bits by comparisons. For $\ell\le n-1$ and a string $\beta\in\{0,1\}^\ell$ let $\phi(\beta)$ be the following ranking. Start with the name $1$ alone. For $j=1,\dots,\ell$ in turn, put the name $j+1$ above all names placed so far if $\beta_j=1$, and below all of them if $\beta_j=0$. Finally put the names $\ell+2,\dots,n$ at the bottom in increasing order. Later steps do not change the order of names already placed. So for names $a<b\le\ell+1$ the ranking $\phi(\beta)$ places $b$ above $a$ exactly when $\beta_{b-1}=1$, and its answers to comparisons with a name larger than $\ell+1$ do not depend on $\beta$. Every comparison reads at most one bit of $\beta$, and every bit is read by some comparison, so $\phi$ is injective.

\begin{lem}[Encoding]\label{lem:encoding}
Let $\ell\le n-1$ and let $\mathcal X,\mathcal Y\subseteq\{0,1\}^\ell$ have the same projection on every set of at most $t$ coordinates. Then $\phi(\mathcal X)\approx_t\phi(\mathcal Y)$.
\end{lem}
\begin{proof}
A query of width $t$ reads a set $J$ of at most $t$ bits, and the answer vector of $\phi(\beta)$ is a function of $\res\beta J$ that is the same for all strings $\beta$.
\end{proof}

\begin{prop}[Parity]\label{prop:parity}
Let $1\le t\le n-2$. There are disjoint populations $A$ and $B$ of size $2^t$ with $A\approx_tB$.
\end{prop}
\begin{proof}
Let $\mathcal X$ and $\mathcal Y$ be the strings of even and of odd weight in $\{0,1\}^{t+1}$. Every assignment of $t$ coordinates has exactly one completion in each. Apply Lemma~\ref{lem:encoding} with $\ell=t+1$.
\end{proof}

For $t=1$ and $n=3$ these are $\{123,321\}$ and $\{213,312\}$. Each single comparison receives both answers from both populations. The uniform distributions on the two parity populations also have the same frequencies on every query of width $t$, so frequencies do not help here.

\begin{prop}[Adding one ranking]\label{prop:cap}
Let $1\le b\le n-1$. There are populations of sizes $b$ and $b+1$, one contained in the other, that are indistinguishable at width $b-1$.
\end{prop}
\begin{proof}
Let $P$ be a ranking and $P_1,\dots,P_b$ its neighbours obtained by exchanging the names in places $i$ and $i+1$. A query of width $b-1$ omits the comparison in which some $P_i$ differs from $P$, and this $P_i$ answers it as $P$ does. So $\{P_1,\dots,P_b\}\approx_{b-1}\{P,P_1,\dots,P_b\}$.
\end{proof}

As sets of strings, the two parity classes and the unit strings with and without the zero string are standard examples \cite[arXiv version, pp.~3--4]{tate}.

\begin{proof}[Proof of Theorem~\ref{thm:width}]
By Corollary~\ref{cor:identified}, and because a query of width $t$ is also a query of any larger width, the classes are identified at the stated widths. Each class has at least two members, so width $0$ never suffices. It remains to find, when the stated width $v$ is at least $2$, two members of the class that are indistinguishable at width $t=v-1$. Note that $1\le t\le n-2$.

(1) Here $t\le h(k)-1$. If $2t+1\le k$, use Proposition~\ref{prop:centres}. This covers $k\ge5$, where $t\le\lceil k/2\rceil-1$, and it covers $k=3$ and the case $k=4$, $t=1$. The remaining cases are $(k,t)=(2,1)$ and $(4,2)$, where Proposition~\ref{prop:parity} gives two populations of size $2^t=k$.

(2) If $K=2$ then $t=1$, and Proposition~\ref{prop:parity} gives two populations of size $2$. If $K\ge3$ then $v=\min(K-1,n-1)$, and Proposition~\ref{prop:cap} with $b=v$ gives populations of sizes $b$ and $b+1\le K$ that are indistinguishable at width $b-1$.
\end{proof}

\paragraph{The same statement for pools.}
Consider the matrix with one column for every ranking and one row for every pair of a query $S$ of at most $t$ comparisons and a vector in $\{0,1\}^S$, with entry $1$ if the ranking gives this vector. A column is \emph{covered} by a set of others if in every row where it has a $1$ one of them has a $1$. The matrix is \emph{$d$-disjunct} if no column is covered by $d$ or fewer others. By (O1) it is $t$-disjunct, and by Proposition~\ref{prop:cap} it is not $(t+1)$-disjunct when $n\ge t+2$. A $t$-disjunct matrix separates the sets of at most $t$ columns. By Theorem~\ref{thm:width} this matrix also separates the sets of at most $t+1$ columns for $t\ge2$, and the sets of exactly $k$ columns for every $k\le2t$ when $t\ge3$. An equivalence that goes back to Kautz and Singleton \cite[Theorems~3 and~4]{ks}, given in this form by Chen and Hwang \cite[Theorem~1]{chenhwang}, links the two parts of the theorem. A matrix without zero columns separates the nonempty sets of at most $K$ columns exactly when it separates the sets of exactly $K$ columns and no column is covered by $K-1$ or fewer others. Indeed, coverage makes adding the covered column invisible. Conversely, in a collision with one set smaller than $K$, a column of the other set outside it would be covered. If there is none, interchange the sets.

Proposition~\ref{prop:centres} has a counterpart for arbitrary pools. Chen and Hwang \cite[pp.~662--664, Theorem~2]{chenhwang} consider a matrix with more than $2d$ columns. If it separates the sets of exactly $2d$ columns, adding at most one row makes it $d$-disjunct. Their proof takes two columns, each covered by at most $d$ others, where the set covering the second contains the first. It deletes one or the other of the two from the union of all these columns. For two neighbouring rankings and their neighbours, with $d=t+1$, this gives the populations of Proposition~\ref{prop:centres} at $k=2t+1$.

\section{How far apart indistinguishable populations can be}\label{sec:apart}
We prove Theorem~\ref{thm:overlap}. The bounds hold for sets of objects in any system of tests as in Section~\ref{sec:collisions}, and we prove them there, for $t\ge0$. Write $f(m,t)=1+m(t+1)-\binom{m+1}2$. For sets $A\approx_tB$ we call the members of $A\mathbin{\triangle} B$ \emph{private} and those of $A\cap B$ \emph{common}.

\paragraph{Witness sets.}
For a word $x$ in a finite set $W$ of distinct binary words, let $w_W(x)$ be the minimum number of tests whose answers distinguish $x$ from all other words of $W$. Such tests form a \emph{witness set} or \emph{specifying set} \cite{klrs,witness}.

\begin{lem}[Sum of witness sizes]\label{lem:witness}
Let $M\subseteq W$ consist of $m\ge1$ words. Then
\[
 \sum_{x\in M} w_W(x)\le |W|+\binom m2-1.
\]
For every $m$ there are $M$ and $W$ with equality.
\end{lem}
\begin{proof}
For $m=1$ choose one test against each rival. Otherwise split on a test separating two words of $M$, leaving $m_0,m_1\ge1$ of them in the two cells. In each cell construct witnesses recursively and add the splitting test to each. The sum of the sizes is at most
\[
 |W|+\binom{m_0}2+\binom{m_1}2-2+m
 =|W|+\binom m2-1-(m_0-1)(m_1-1).
\]
This proves the bound and constructs witnesses satisfying it. For equality let $W$ consist of the zero vector, the $m$ unit vectors and all pairs on $m$ coordinates. Each unit vector needs all $m$ coordinates to distinguish it from its neighbours, and the sum for the unit vectors is $m^2=|W|+\binom m2-1$.
\end{proof}

Kushilevitz, Linial, Rabinovich and Saks \cite[pp.~378--379]{klrs} bound this sum by $|W|+m^2-2m$ and use recursive splitting for the average witness size. Charging each split only to the specified words in its cell saves $(m-1)(m-2)/2$ in that bound.

\begin{proof}[Proof of Theorem~\ref{thm:overlap}]
(a) Take $W=A\cup B$ and let $M=A\mathbin{\triangle} B$ consist of the $m$ private words. Each of them needs at least $t+1$ tests to distinguish it in $W$, since it is $t$-covered by the opposite set. By Lemma~\ref{lem:witness},
\[
 m(t+1)\le |A\cap B|+m+\binom m2-1,
\]
which is (a).

Equality is impossible for $m\ge t+3$, by induction on $t$. For $t=0$ we have $f(m,0)<0$. For $t\ge1$ split as above. By (O2) the common parts in the cells have sizes at least $f(m_b,t-1)$. These lower bounds sum to $f(m,t)+(m_0-1)(m_1-1)$, so equality forces $(m_0-1)(m_1-1)=0$ and equality in both cells. One of the cells then has $m-1\ge(t-1)+3$ objects that lie in exactly one of the two sets, and there equality is impossible by induction.

(b) Here $m=2r$ and $|A\cap B|=k-r$, and (a) reads $k-r\ge1+2r(t+1)-r(2r+1)$.

(c) We use induction on $t$. Both sets are nonempty by Lemma~\ref{lem:collision}(a), which settles $t=0$. For $t\ge1$ take $x\in A$, $y\in B$ and a test with $x(i)=0$, $y(i)=1$. The cells $A_0$ and $B_0$ are disjoint and $A_0$ is nonempty, so $A_0\ne B_0$. Likewise $A_1\ne B_1$. By (O2) and induction each of the four cells has at least $2^{t-1}$ members.

\emph{Equality.} Let $1\le m\le t+1$ and let $e_1,\dots,e_{t+1}$ be the unit strings in $\{0,1\}^{t+1}$. Let $\mathcal Z$ consist of the zero string and of all strings $e_i+e_j$ with $i\le m$ and $j\ne i$. It has $1+\binom m2+m(t+1-m)=f(m,t)$ members. Each $e_i$ with $i\le m$ has, on every set $J$ of $t$ coordinates, the same projection as some member of $\mathcal Z$. If $J$ omits the coordinate $i$ take the zero string, and if it omits $j\ne i$ take $e_i+e_j$. So any two sets formed by $\mathcal Z$ and some of the strings $e_1,\dots,e_m$ have the same projections on $t$ coordinates. Divide these $m$ strings between two such sets in any way and apply Lemma~\ref{lem:encoding} with $\ell=t+1\le n-1$. This gives equality in (a) for $m\le t+1$, and giving $r$ strings to each side when $m=2r$ gives equality in (b).

For $m=t+2$ let $\mathcal Z'$ consist of all strings $e_i+e_j$ with $i<j$ in $\{0,1\}^{t+1}$, and compare $\mathcal Z'\cup\{e_1,\dots,e_{t+1}\}$ with $\mathcal Z'\cup\{0\}$. If $J$ omits the coordinate $i$, then $e_i$ and $0$ have the same projection on $J$, and so have $e_j$ and $e_i+e_j$ for $j\ne i$. So the two sets have the same projections on $t$ coordinates, and $|\mathcal Z'|=\binom{t+1}2=f(t+2,t)$. Lemma~\ref{lem:encoding} again gives equality in (a). Proposition~\ref{prop:parity} gives equality in (c).
\end{proof}

\paragraph{Relation to known results.}
For sets of strings of length $t+1$ the bound (a) is known in another form. There $A\approx_tB$ means that every string adjacent to a member of $A\setminus B$ lies in $B$ and every string adjacent to a member of $B\setminus A$ lies in $A$. So all vertices of the cube $\{0,1\}^{t+1}$ that are adjacent to one of these $m$ strings, and are not among them, are common to $A$ and $B$. Conversely, let $M$ be any set of $m$ vertices and $C$ the set of further vertices adjacent to $M$. Then $C$ with the members of $M$ of even weight and $C$ with those of odd weight have the same projections on $t$ coordinates. Hence for strings of this length the least common part is the least number of further vertices adjacent to a set of $m$ vertices. This number is determined by Harper's theorem \cite{harper}, which we use in the form of \cite[Theorem~1]{raty}, and for $m\le t+2$ it equals $f(m,t)$ \cite[Theorem~2.1]{yangmeng}, a formula credited there to earlier work. Theorem~\ref{thm:overlap}(a) extends the bound to arbitrary separating tests, whose number may be much larger than $t+1$. For $m\le2$ this extension follows already from the bound of \cite{klrs} on the sum of witness sizes, which then agrees with that of Lemma~\ref{lem:witness}. The bound (c) is known when the frequencies agree as well. Then the two disjoint populations form a trade, and each side of a trade has at least $2^t$ members \cite[Lemma~4]{trades}. Here only the sets of answer vectors are assumed to agree.

\paragraph{The first case without equality.}
For $m\ge t+3$ the bound (a) of Theorem~\ref{thm:overlap} is not attained. At $m=t+3$ we can say by how much it falls short.

\begin{prop}[One more private object]\label{prop:three}
Let $t\ge3$, and let $A\approx_tB$ be sets of objects with $|A\mathbin{\triangle}B|=t+3$. Then
\[
 |A\cap B|\ \ge\ \binom{t+1}2+\left\lceil\frac{t-1}3\right\rceil .
\]
For $n\ge t+3$ there are populations with equality.
\end{prop}

On strings of length $t+1$ the minimum is $\binom{t+1}2+t-2$, by a result of X.~Yang, Cao, Megson and Luo \cite{yangcao} quoted in \cite[Theorem~2.2]{yangmeng}. This is strictly larger for $t\ge4$.

\begin{proof}
Let $m=t+3$. If some test splits the private words into groups of sizes $m_0,m_1\ge2$, the proof of Theorem~\ref{thm:overlap}(a) gives at least $f(m,t)+(m_0-1)(m_1-1)\ge\binom{t+1}2-2+t$ common words. Otherwise every test varying on the private words singles out one of them. At most one word is never singled out, since the tests separate them. Choose $q=t+2$ tests singling out distinct private words, and orient each so that its exceptional value is $1$. On these tests the private words are the $q$ unit vectors and zero.

For a common word $z$ let $S_z\subseteq\{1,\ldots,q\}$ be its support on the chosen tests. Count different words with the same support separately. Fix $i$ and take any set $U$ of the other indices. Then
\[
 N_i(U)=\#\{z\in A\cap B:i\in S_z\subseteq U\cup\{i\}\}\ \ge\ |U|-1 .
\]
Indeed, if $|U|\ge2$, fix the answer at $i$ to $1$ and all answers outside $U\cup\{i\}$ to $0$. Only one private word remains. By (O2) the two cells agree at width $t-(q-|U|)=|U|-2$, so Lemma~\ref{lem:collision}(a) gives the bound for the smaller cell.

Put $D_i=\sum_{z:i\in S_z}1/|S_z|$. Let $\eta$ count supports $\{i\}$. If $\eta=0$, let $R$ consist of the $r$ indices $j\ne i$ for which $\{i,j\}$ never occurs. Each pair $U\subseteq R$ forces the triple $U\cup\{i\}$ by the bound on $N_i(U)$. Hence
\[
 D_i\ge\frac{q-1-r}2+\frac13\binom r2
 =\frac t2-\frac16+\frac{(r-2)^2}6.
\]
If $\eta\ge1$, include each of the other $q-1$ indices in $U$ independently with probability $2/3$. Then $\mathbb E N_i(U)\ge 2(q-1)/3-1$. Singletons contribute $\eta$. A support of size $j\ge2$ containing $i$ contributes $(2/3)^{j-1}\le4/(3j)$, with equality for $j=2,3$. Thus
\[
 D_i\ge\eta+\frac34\bigl(2(q-1)/3-1-\eta\bigr)
 =\frac t2+\frac{\eta-1}4.
\]
Summing gives $|A\cap B|\ge\sum_iD_i\ge q(t/2-1/6)=\binom{t+1}2+(t-1)/3$. This count uses only that $t+2$ tests single out different private words. It does not use that there are just $t+3$ of them.

For equality, partition the $q$ indices into $a$ triples and some pairs, with $a$ as large as possible. Then $q-3a\in\{0,2,4\}$. Take as common supports all pairs from different parts and all the triples of the partition. Each index belongs to exactly $t$ supports, disjoint outside that index. Thus there are $(qt-a)/2$ supports, less than one above $q(t/2-1/6)$. Add all unit vectors to one set and zero to the other. Any $t$ tests omit an index, so zero agrees with its unit vector. For each queried index one of its $t$ supports avoids all other queried indices, matching its unit vector. Apply Lemma~\ref{lem:encoding} with $\ell=q$.
\end{proof}

\paragraph{The exact number of missed rankings.}
Suppose we know the size $1\le k\le n!$ and may ask all queries of width $t$. We must output a set $\widehat A$ of $k$ rankings and incur loss $|A\setminus\widehat A|$. Write $D(n,k,t)$ for the minimum, over deterministic strategies, of the largest loss on $\cA_k$. A consistent answer can miss at most as many members as two indistinguishable sets can exchange. A matching lower bound requires a family of alternatives that defeats every estimate, including inconsistent ones.

\begin{prop}[Exact error]\label{prop:boundary}
Let $t\ge4$ and $1\le k\le\lfloor(t+1)^2/2\rfloor+1$, or $t=3$ and $1\le k\le7$. Put
\[
 R=\max\bigl\{r\in\mathbb Z: 0\le r\le(t+1)/2,\quad 2r(t-r+1)+1\le k\bigr\}.
\]
Any two sets of $k$ objects with $A\approx_t B$ satisfy $|A\setminus B|\le R$. For rankings with $n\ge t+2$ we have $D(n,k,t)=R$. In particular, two different indistinguishable sets of size $k$ differ by a single replacement if $t\ge4$ and $k\le4t-4$, or $t=3$ and $k\le7$.
\end{prop}
\begin{proof}
The quadratic in Theorem~\ref{thm:overlap}(b) decreases beyond $(t+1)/2$. We first rule out that branch. For any two sets with equal replies let $m=|A\mathbin{\triangle}B|$ and $H=|A|+|B|$. We claim
\[
 m\ge t,\quad t\ge2\qquad\Longrightarrow\qquad H\ge t^2+2t .
\]
At $t=2$ both sets have at least four members by Lemma~\ref{lem:collision}(b) or (c). For $t\ge3$ split on any test varying among the private objects, with private counts $m_0,m_1\ge1$. If one count is at least $t-1$, that cell contributes at least $t^2-1$ by induction. The other contributes at least $2t+1$ by Lemma~\ref{lem:collision}(a) and (b) at width $t-1$. Indeed, both sizes are at least $t$, and equality in both would force incomparability and sizes at least $2(t-1)>t$. If both counts are at most $t-2$, Theorem~\ref{thm:overlap}(a) in each cell gives
\[
 H_b\ge2+2t m_b-m_b^2\ge 2+(t+2)m_b,
\]
so $H\ge4+(t+2)m$. This proves the claim.

Return to $|A|=|B|=k$. For $t=3$ the claim gives $m<3$ since $2k\le14$. For $t\ge4$ suppose $m\ge t+2$. Every test varying among the private objects must single out one private object. Indeed, if both counts are at least two and one is at least $t-1$, the other cell contributes at least $4(t-1)$ by Lemma~\ref{lem:collision}(b) or (c). Thus
\[
 H\ge t^2-1+4(t-1)>2\lfloor(t+1)^2/2\rfloor+2 ,
\]
where at $t=4$ the two sides are $27$ and $26$. If both counts are at most $t-2$, the bound $4+(t+2)m$ gives the same contradiction.

All but at most one private object must therefore be singled out, since the tests separate objects. Choose one such test per singled-out object and orient it so that its exceptional value is $1$. Write $C_i$ for the set of common objects scoring $1$ on the $i$th chosen test. Take any $t$ of the chosen tests in any order. Among objects scoring $1$ on the $j$th and $0$ on the preceding tests there is precisely one private object. By (O2) and Lemma~\ref{lem:collision}(a) at width $t-j$, there are at least $t-j+1$ common objects there. These cells are disjoint, so
\[
 |A\cap B|\ge\binom{t+1}2,\qquad H=2|A\cap B|+m\ge t(t+1)+m .
\]
Since $m\ge t+2$ and $H\le(t+1)^2+2$, there is equality in the common count. For every ordering the first three cells thus have $t,t-1,t-2$ common objects. It follows successively that $|C_i|=t$, $|C_i\cap C_j|=1$ for $i\ne j$, and all triple intersections are empty. Hence each $C_i$ meets at most $t$ others. There are at most $t+1$ chosen tests and at least $m-1\ge t+1$.

Consequently $m=t+2$. On the chosen tests the private objects are the unit vectors and the zero vector, and the common objects are exactly the $\binom{t+1}2$ vectors of weight two. Omitting any one chosen test, the all-zero reply comes only from the private zero and the unit vector of that test. They must belong to opposite sets, for every choice of the omitted test. This contradicts equal sizes.

Thus $m\le t+1$ in all cases, and Theorem~\ref{thm:overlap}(b) gives $|A\setminus B|\le R$. Any consistent estimate attains this upper bound on the loss. For the converse let $r=R>0$. Use the equality construction of Theorem~\ref{thm:overlap} with $m=2r$, padding its common part to size $k-r$ with fresh rankings. There is room since $n!\ge k+r$ for $n\ge t+2$ in this range. Adjoin \emph{any} $r$ of the $2r$ private rankings. All these populations have identical replies. If an estimate contains $s$ of the $2r$ rankings, choose the $r$ actual ones to overlap them in just $\max(0,s-r)$ places. The total overlap is at most
\[
 \min(k-r,k-s)+\max(0,s-r)\le k-r .
\]
This proves $D(n,k,t)\ge r$. The last assertion follows by substituting $r=2$ in the quadratic, which is increasing on the indicated interval.
\end{proof}

The ranges for a single replacement are best possible on $n\ge t+2$ names. At $k=4t-3$ for $t\ge4$ use the example with $r=2$, and at $k=8$ for $t=3$ use the parity populations. For $1\le t\le2$ the two parity populations with a fresh ranking added to both have size $2^t+1=2t+1$ and exchange $2^t$ rankings.

The formula for the loss also ends at $k=7$ for $t=3$. At $k=8$ the two parity populations are disjoint, so every estimate misses at least four members of one of them, while $R=1$. For $t\ge4$ the next proposition says where the formula ends. For even $t$ and $n\ge t+3$ the range of Proposition~\ref{prop:boundary} is best possible. For odd $t$ it can be extended, and for $n\ge t+4$ the formula fails two sizes after the longer range.

\begin{prop}[Equality at $m=t+2$, and larger populations]\label{prop:beyond}
Let $R$ be defined as in Proposition~\ref{prop:boundary}, for every $k\ge1$.
\begin{enumerate}
\item[\textup{(a)}] Let $t\ge1$, and let $A\approx_tB$ be sets of objects with $|A\mathbin{\triangle}B|=t+2$ and equality in Theorem~\ref{thm:overlap}(a). Then $A$ or $B$ contains exactly one of the $t+2$ private objects. For $n\ge t+3$ any other division of $t+2$ private rankings occurs with one more common ranking.
\item[\textup{(b)}] Let $t\ge4$ be even and $n\ge t+3$. Then $D(n,k,t)\ge t/2+1>R$ whenever $t^2/2+t+2\le k\le n!-t/2-1$. The first of these sizes is the first one after the range of Proposition~\ref{prop:boundary}.
\item[\textup{(c)}] Let $t\ge5$ be odd, and put $K=(t+1)^2/2+\lceil(t-1)/3\rceil$. The conclusions of Proposition~\ref{prop:boundary} hold for all $k\le K$. For $n\ge t+4$ we have $D(n,k,t)\ge(t+3)/2>R$ whenever $K+2\le k\le n!-(t+3)/2$.
\end{enumerate}
\end{prop}
\begin{proof}
(a) By the proof of Theorem~\ref{thm:overlap}, equality implies that every test varying on the private objects singles out one of them. Since the tests separate objects, at most one private object is never singled out. Choose $t+1$ tests that single out different private objects, and orient each so that its exceptional value is $1$. On these tests the private objects are zero and the $t+1$ unit vectors. Take any $t$ of the tests. The disjoint cells in the proof of Proposition~\ref{prop:boundary} contain at least $\binom{t+1}2$ common objects, which is all of them. So no common object has the value $0$ on all $t$ tests. Just two private objects do, zero and the unit vector of the omitted test. Since $A$ and $B$ give the same reply, one of these two belongs to $A$ and the other to $B$. This holds for every omitted test, so all unit vectors are in the same set, and zero is in the other.

Now let $n\ge t+3$. In $\{0,1\}^{t+2}$ let the common strings be all $e_i+e_j$ with $i<j\le t+1$ and the string $e_{t+2}$. We claim that on every set $J$ of $t$ coordinates each of the strings $0,e_1,\dots,e_{t+1}$ agrees with one of them. If $J$ omits the last coordinate, $0$ agrees with $e_{t+2}$ on $J$. Otherwise $J$ omits two coordinates $i,j\le t+1$, and $0$ agrees with $e_i+e_j$. If $i\notin J$, then $e_i$ agrees with $0$ on $J$. If $i\in J$, then $J$ omits some $j\le t+1$ different from $i$, and $e_i$ agrees with $e_i+e_j$. By Lemma~\ref{lem:encoding} with $\ell=t+2$ we obtain $\binom{t+1}2+1$ common rankings to which any of $t+2$ others may be added without changing a reply at width $t$.

(b) Put $r=t/2+1$. Take the common rankings just found, add $k-r-\binom{t+1}2-1$ fresh rankings and any $r$ of the $2r$ others. All these populations have the same replies, and the last argument in the proof of Proposition~\ref{prop:boundary} shows that every estimate misses at least $r$ rankings of one of them. The smallest size is $\binom{t+1}2+1+r=t^2/2+t+2$, and $R\le t/2$.

(c) Suppose that $A\approx_tB$ are sets of size $k\le K$ with $m\ge t+2$ private objects. As $m$ is even, $m\ge t+3$. Suppose first that some test has at least two private objects on each side. If one side has at least $t-1$ of them, it contributes at least $t^2-1$ to $H=2k$ by the claim in the proof of Proposition~\ref{prop:boundary}, and the other side contributes at least $4(t-1)+2$ by Lemma~\ref{lem:collision}(b) and~(c). So $H\ge t^2+4t-3>2K$. If both sides have at most $t-2$ of them, then $H\ge4+(t+2)(t+3)>2K$ as in that proof. So every test varying among the private objects singles out one of them, and at least $m-1\ge t+2$ of them are singled out. The count in the proof of Proposition~\ref{prop:three} now gives $|A\cap B|\ge\binom{t+1}2+\lceil(t-1)/3\rceil$, and hence
\[
H=2|A\cap B|+m\ge t(t+1)+2\left\lceil\frac{t-1}3\right\rceil+t+3=2K+2 ,
\]
a contradiction. So $m\le t+1$, and the end of the proof of Proposition~\ref{prop:boundary} applies.

For the last assertion take the common strings of length $q=t+2$ from the proof of Proposition~\ref{prop:three}, append a zero to each of them, and add the string that marks only the new coordinate. Let $J$ be a set of $t$ coordinates. If $J$ omits the new coordinate, zero agrees with the new string on $J$. Otherwise $J$ omits three of the $q$ indices. Two of them lie in different parts of the partition, or all three form a part, so zero agrees with a common string again. A unit vector $e_i$ with $i\le q$ agrees with zero on $J$ if $i\notin J$, and with one of its $t$ supports if $i\in J$, as before. Hence for $n\ge t+4$ any of the $t+3$ strings $0,e_1,\dots,e_q$ may be added, by Lemma~\ref{lem:encoding}, and we conclude as in (b) with $r=(t+3)/2$. The smallest size is $\binom{t+1}2+\lceil(t-1)/3\rceil+1+r=K+2$.
\end{proof}

\paragraph{Most of the population.}
For $m\ge2t+2$ the bound (a) of Theorem~\ref{thm:overlap} is empty. The next proposition gives a bound for larger $m$. It follows that a width of order $\sqrt k$ already determines most of a population, whereas Theorem~\ref{thm:width} asks for about $k/2$ comparisons to determine all of it.

\begin{prop}[Most of the population]\label{prop:most}
Let $t\ge2$.
\begin{enumerate}
\item[\textup{(a)}] Let $A\approx_tB$, and let $m$ be the number of rankings that belong to exactly one of them. If $t<m<2^{t+1}$, then $|A\cap B|\ge\binom{t+2-l}2$, where $l=\lfloor\log_2m\rfloor$.
\item[\textup{(b)}] Let $A\approx_t B$ and $|A|=|B|=k\le t^2/4$. Then each population has fewer than $k/t$ rankings that the other lacks. At these sizes a strategy using at most $8k\lceil n^2/t\rceil$ queries achieves the minimum worst-case loss $D(n,k,t)$.
\item[\textup{(c)}] Let $n\ge t^2+2t$. There are populations $A\approx_tB$ of the same size $k\le\frac52t^2$ such that each has at least $k/5$ rankings that the other lacks.
\end{enumerate}
\end{prop}
\begin{proof}
(a) We use the minority ordering of \cite[Lemma~4]{klrs}. Among any $m'\ge1$ objects there is one that at most $\lfloor\log_2m'\rfloor$ tests tell apart from all the others. While two or more objects are left, take a test on which two of them differ and keep the smaller of the two groups. So the $m$ objects that lie in exactly one of the two sets can be listed as $x_1,\dots,x_m$ such that, for every $j$, a set $T_j$ of at most $l$ tests tells $x_j$ apart from $x_{j+1},\dots,x_m$. Let $S_j$ consist of $T_j$ and, for each $i<j$, of one test in $T_i$ on which $x_i$ and $x_j$ differ. Let $E_j$ be the set of all objects that agree with $x_j$ on $S_j$. Then $E_j$ contains none of the other $m-1$ objects. For $i<j$ the sets $E_i$ and $E_j$ are disjoint, because $S_i$ and $S_j$ share a test on which $x_i$ and $x_j$ differ. By (O2), applied $|S_j|\le l+j-1$ times, $A\cap E_j\approx_{t+1-l-j}B\cap E_j$ for $j\le t+1-l$. These two sets differ in the object $x_j$ alone, so the smaller one is their common part, and it has at least $t+2-l-j$ members by Lemma~\ref{lem:collision}(a). As $t+1-l\le m$, the sum over $1\le j\le t+1-l$ gives $|A\cap B|\ge\binom{t+2-l}2$.

(b) If $t=2$ then $k\le1$ and (O1) gives equality of the populations. Otherwise Proposition~\ref{prop:boundary} gives $r=|A\setminus B|\le(t+1)/2$. For $r>0$ we have $k\ge2r(t-r+1)+1>rt$. The query bound is proved in Section~\ref{sec:strategy}.

(c) Let $q$ be the power of two with $t\le q<2t$, and consider the affine plane with $q^2$ points over the field with $q$ elements. Its lines form $q+1$ parallel classes of $q$ lines each. Choose $t$ of these classes, and let $\Pi$ be the union of $\lceil t^2/q\rceil$ lines of a further class. It has at least $t^2$ and at most $t^2+q-1\le t^2+2t-2$ points. A line of the chosen classes meets each of these lines in one point, so it has at least two points in $\Pi$, as $t^2>q$. We use strings with one coordinate for each point of $\Pi$. Let $\mathcal Z$ consist of the zero string and of the $tq$ strings that mark the points of $\Pi$ on one line of the chosen classes. These strings are different, because two lines have at most one common point. We claim that each unit string $e_p$ has on every set $J$ of at most $t$ coordinates the same projection as some member of $\mathcal Z$. If $p\notin J$, take the zero string. Let $p\in J$. The $t$ chosen lines through $p$ meet only in $p$, so each of the at most $t-1$ other points of $J$ lies on at most one of them. Hence one of these lines contains no point of $J$ except $p$, and its string will do. Now add $r=\lfloor t^2/2\rfloor$ unit strings to $\mathcal Z$ to form $\mathcal X$, and $r$ others to form $\mathcal Y$. This is possible because $2r\le t^2$, and because $\mathcal Z$ contains no unit string. By the claim $\mathcal X$ and $\mathcal Y$ have the same projections on $t$ coordinates. Lemma~\ref{lem:encoding} with $\ell=|\Pi|\le n-1$ gives populations $A\approx_tB$ of size $k=1+tq+r\le1+t(2t-1)+\frac12t^2\le\frac52t^2$. Moreover $4r\ge2t^2-t+1\ge1+tq$, so $r\ge k/5$.
\end{proof}

This construction uses the line and unit vectors of Kushilevitz, Linial, Rabinovich and Saks \cite[Theorem~1]{klrs}, who work in a projective plane to give a lower bound on average witness size. Selecting parallel classes of an affine plane is also the two-information-digit case of the superimposed codes of Kautz and Singleton \cite[Section~V-B]{ks}. Here the common set alone matches every unit vector on every query, which allows arbitrary subsets of unit vectors to be added.

In particular, the argument with all $r$-subsets in Proposition~\ref{prop:boundary} gives loss at least $r$ in (c). For all large $k$, put $t=\lfloor\sqrt{2k/5}\rfloor$ and suppose $n\ge k/2$. Then $t^2+2t\le n$, and padding the common set to total population size $k$ gives loss at least $\lfloor t^2/2\rfloor=k/5-O(\sqrt k)$. Reducing the width cannot help. Conversely, $t=\lceil2\sqrt k\,\rceil$ gives loss less than $\sqrt k/2$ by (b). Thus for these $n$ the width needed to miss a vanishing fraction has order $\sqrt k$.

Parts (a) and the overlap bound in (b) hold for arbitrary separating binary tests. For $t<m\le t^2$ and $n\ge t^2+2t$, the least common part has order $t^2$. Indeed, in (a) we have $l\le2\log_2 t$, and in (c) any $m$ of the unit vectors may be divided between the sets. The cube $\{0,1\}^{t+1}$ requires more common words at $m=t^2$ for large $t$. Its first $t^2$ vertices in simplicial order contain all vertices of weights zero through two for $t\ge4$. Their closed neighbourhood contains all vertices of weight at most three. Hence by Harper's theorem any $t^2$ vertices have at least $\sum_{i=0}^3\binom{t+1}i-t^2=(t+1)(t^2-4t+12)/6$ further neighbours.

A smaller example has $t=4$ and $m=9$. The twelve lines of the affine plane on nine points suffice as common part. Every point lies on four lines. The zero string is unnecessary because any five points contain a line. Otherwise each of the four parallel classes would contain at most two pairs from the five points, fewer than the ten pairs in total. Thus some line avoids any four specified points. In the five-dimensional cube the first nine vertices in simplicial order consist of the zero vector, five unit vectors and the pairs $12,13,14$. Their closed neighbourhood also contains the seven remaining pairs and the six triples containing $1$, giving the minimum of $13$ further neighbours.

\section{Running a procedure for one object on a population}\label{sec:strategy}
This section proves the upper bound of Theorem~\ref{thm:cost} and the algorithmic assertion of Proposition~\ref{prop:most}(b). The lemmas hold for objects and tests as in Section~\ref{sec:collisions}.

Call a pair $(t,k)$ \emph{admissible} if $t\ge1$, $1\le k\le2t$, and $k<2t$ when $t\le2$. For an admissible pair let $\cC(t,k)$ be the class of nonempty sets of at most $k$ objects if $k\le t+1$, and the class of sets of exactly $k$ objects if $k>t+1$. Put $\tau=0$ in the first case and $\tau=1$ in the second. Except where we explicitly allow larger populations $(t,k)$ is admissible, the hidden set $A$ belongs to $\cC(t,k)$, and all queries have width $t$.

\paragraph{States.}
For a finite set $L$ of tests let $F_L=\res AL$ be the set of words of $A$ on $L$. It has at most $k$ members. A \emph{state} on $L$ is a pair $(C,U)$ of disjoint sets of words on $L$ with
\[
C\subseteq F_L\subseteq C\cup U,\qquad|U|\le\tau.
\]
The words in $C$ are certain and a word in $U$ is undecided. If $|C|=k$ then $F_L=C$ and we delete $U$. So $W=C\cup U$ always has at most $k$ words. When $k>t+1$, an undecided word can be necessary. The tests in $L$ need not separate the members of $A$, so the number of words of $A$ on $L$ is not known, and by Remark~\ref{rem:two} queries inside $L$ may be unable to decide one word.

\paragraph{Isolation.}
Let $W$ be a set of words on $L$. A word $u\in W$ is \emph{$s$-isolated in $W$} if some set $S\subseteq L$ of at most $s$ tests has $\res uS\ne\res vS$ for every other $v\in W$. Suppose $F_L\subseteq W$. If $u$ is $t$-isolated by $S$, the query $S$ decides whether $u\in F_L$, because $u$ is the only word of $W$ that restricts to $\res uS$. If $u$ is $(t-1)$-isolated by $S$ and $y$ is a further test, the query $S\cup\{y\}$ shows which of the two extensions of $u$ to $L\cup\{y\}$ are words of $A$. The decoder of \cite[pp.~14--15]{eve} treats the patterns that fewer than $t$ tests single out in the same way. Its rule for one further test on $t+1$ patterns of length $t$ is a case of Lemma~\ref{lem:append}.

\begin{lem}[Isolation]\label{lem:isolation}
Let $W$ be a set of words on $L$ and $s\ge0$. Any $m\ge1$ specified words contain an $s$-isolated word if
\[
 |W|<g_s(m):=1+m(s+1)-\binom m2.
\]
In particular, the following hold.
\begin{enumerate}
\item[\textup{(i)}] If $|W|\le s+1$, every word of $W$ is $s$-isolated in $W$.
\item[\textup{(ii)}] If $|W|\le2s+1$, all words of $W$ but at most one are $s$-isolated in $W$.
\item[\textup{(iii)}] If $|W|\le3s$, all words of $W$ but at most two are $s$-isolated in $W$.
\end{enumerate}
\end{lem}
\begin{proof}
The proof of Lemma~\ref{lem:witness} constructs witnesses for the specified words whose total size is less than $m(s+1)$. Take a shortest one among them. The three cases use $m=1,2,3$.
\end{proof}

\begin{lem}[Pruning]\label{lem:prune}
Let $C$ and $U$ be disjoint sets of words on $L$ with $C\subseteq F_L\subseteq C\cup U$ and $|U|\le t+1$. With at most $\max(|U|-\tau,0)$ queries one can decide words of $U$, moving them to $C$ or deleting them, until at most $\tau$ of them are left.
\end{lem}
\begin{proof}
If $|C|\ge k$ then $F_L=C$ and all of $U$ is deleted. Otherwise $|C|\le k-1\le2t-1$. If $|U|\ge3$ then $|C\cup U|\le3t$, and if $|U|=2$ then $|C\cup U|\le2t+1$. In both cases Lemma~\ref{lem:isolation} provides a word of $U$ that is $t$-isolated in $C\cup U$, and one query decides it. Repeat. If one word is left and $\tau=0$, then $|C\cup U|\le k\le t+1$, and this word is $t$-isolated as well.
\end{proof}

\begin{lem}[One more test]\label{lem:append}
Let $(C,U)$ be a state on $L$ and $y$ a test outside $L$. At most $k+1$ queries yield a state on $L\cup\{y\}$ whose words extend words of $C\cup U$.
\end{lem}
\begin{proof}
Let $W=C\cup U$. For each word of $W$ that can be isolated by $t-1$ tests ask the query described above. This yields the set $C'$ of all words of $F_{L\cup\{y\}}$ that extend such words. Let $U'$ consist of both extensions of each of the $H$ remaining words of $W$. Then $C'\subseteq F_{L\cup\{y\}}\subseteq C'\cup U'$. Apply Lemma~\ref{lem:isolation} with $s=t-1$. For $t\ge3$ we have $|W|\le2t\le3(t-1)$, and for $t\le2$ we have $|W|\le2t-1$. So $H\le2$, and $H\le1$ unless $|W|=2t$ and $t\ge3$. In particular $|U'|=2H\le t+1$, and Lemma~\ref{lem:prune} turns $(C',U')$ into a state. If $\tau=1$ this takes at most $(k-H)+\max(2H-1,0)\le k+1$ queries in all. If $\tau=0$ then $|W|\le t+1$, so $H\le1$, and at most $(k-H)+2H\le k+1$ queries are used.
\end{proof}

\paragraph{Extending words a few at a time.}
For this procedure we only require $|A|\le k$ and allow $k>2t$. Suppose we have a list $W$ containing $F_L$ and wish to add $b\le t$ tests outside $L$. Choose $m\ge1$ with
\[
 \max\{|W|,k+2(m-1)\}<g_{t-b}(m).
\]
The procedure returns all words on the enlarged list, up to at most $m-1$ undecided words. Every output word extends a word of $W$.

Order the $b$ new tests. Start with all words of $W$ active, and no full extensions recorded. At a given prefix of the new tests, keep the active words and the distinct restrictions of the recorded full extensions. The two sets are disjoint and their union contains every true word on the prefix, with the old tests included. While at least $m$ words are active, isolate one of them in this union by at most $t-b$ tests, using Lemma~\ref{lem:isolation}. Ask those tests together with all remaining new tests. Filtering for the isolating answers gives precisely the full extensions of the chosen word, possibly none. Record them and remove the word from the active set.

When fewer than $m$ active words remain, replace each by both one-bit extensions and advance to the next prefix. This preserves disjointness and coverage. There are at most $2(m-1)$ active words at the start of each new prefix, and the recorded words contribute at most $k$ restrictions. During a prefix the union can only shrink. This justifies every isolation. At the final prefix use the same rule, leaving the remaining active words undecided. Each query removes one active word and each advance increases the active count by at most $m-1$. Thus the number of queries plus the final number of undecided words is at most
\[
 |W|+b(m-1).
\]

\begin{proof}[Proof of the query bound in Proposition~\ref{prop:most}(b)]
Start with the empty word. Add the $\binom n2$ comparisons, one orientation per pair, in batches of at most $b=\lceil t/8\rceil$. In each batch use the procedure above with
\[
 a=\lceil k/t\rceil,\qquad m=\begin{cases}1&\text{if }2k\le t,\\2a&\text{if }2k>t.\end{cases}
\]
Carry both certain and undecided words to the next batch, so $|W|\le k+m-1$. To justify the procedure we need $g_{t-b}(m)>k+2(m-1)$. For $m=1$ this says $t-b+2>k$. Otherwise
\[
 g_{t-b}(2a)-(k+4a-2)
 =3+(at-k)+a(t-2b-2a-1).
\]
For $t\ge14$, $a\le(t+3)/4$ and $b\le(t+7)/8$, so the last parenthesis is an integer at least $(t-17)/4>-1$. For $2\le t\le13$, substitution of $1\le k\le\lfloor t^2/4\rfloor$ gives minimum differences $g_{t-b}(m)-k-2(m-1)$ of $2,2,2,3,4,5,5,3,5,6,6,7$, respectively.

The number of queries in a batch plus the number of words left undecided is at most $k+(b+1)(m-1)\le2k$. This is clear for $m=1$. If $m=2$, then $2k>t$ gives $b+1\le\lfloor t/2\rfloor+1\le k$. Otherwise $a\ge2$ and $k\ge(a-1)t+1$, so $t+1\le t^2/4$ and $t\ge5$. For $t\ge9$ we have $3(b+1)\le t$, hence $(b+1)(2a-1)\le3(a-1)(b+1)<k$. For $5\le t\le8$ we have $b=1$ and $a=2$, hence $(b+1)(2a-1)=6\le t+1\le k$.

At the end discard words that do not encode rankings. We have $C\subseteq A\subseteq C\cup U$ with $u=|U|\le m-1\le t$. If $n\le t+1$, test every undecided ranking by its consecutive comparisons and recover $A$ exactly. If $t=2$ we already have $u=0$. For $n\ge t+2$ and $t\ge3$, use the value $R$ of Proposition~\ref{prop:boundary}. Set $d=k-|C|$. Completing $C$ by any $d$ members of $U$ misses at most $\min(d,u-d)$ rankings. If $\min(d,u-d)>R$, then $u\ge2R+2$ and
\[
 k < 2(R+1)(t-R)+1
   = f(2R+2,t)+R+1\le f(u,t)+d.
\]
The strict inequality follows from maximality of $R$, since $R+1\le u/2\le t/2$, and $f$ is nondecreasing up to $t$. Thus $|C|+u<g_t(u)$. By Lemma~\ref{lem:isolation} we can decide one word of $U$ in a query. Move it to $C$ if present and delete it otherwise, updating $u,d$ and repeating until $\min(d,u-d)\le R$. Each final query consumes one undecided word already counted in the last batch. There are at most $\lceil\binom n2/b\rceil\le4\lceil n^2/t\rceil$ batches, proving the claim.
\end{proof}

The same procedure covers larger populations. For $t\ge4$, choose any $1\le b\le t-2$ and put $m=t-b-1$. Then
\[
 g_{t-b}(m)-k-2(m-1)=3+\binom{t-b}2-k .
\]
Thus for $k\le\binom{t-b}2+2$ the strategy attains $D(n,k,t)$ in at most $[k+(b+1)(t-b-2)]\lceil\binom n2/b\rceil$ queries. In particular for any fixed $0<\varepsilon<1/4$ the order $O_\varepsilon(k\lceil n^2/t\rceil)$ suffices throughout $k\le(1/2-\varepsilon)t^2$ for all sufficiently large $t$. Above $t^2/4$ take $b=\lfloor\varepsilon t/2\rfloor$, so $\binom{t-b}2\ge t^2/2-bt-t/2\ge(1/2-\varepsilon)t^2$ and each batch costs $O(k)$.

\paragraph{A constant cost for a whole batch.}
Return to an admissible pair. To make the cost independent of $k$ we cut the tests into at most seven blocks, so small that one query can hold two of them, and read the words on all pairs of blocks. This does not show which partial words belong together. We therefore split the population into cells until every test has a value such that the words of the cell with this value vary little. A query that contains a whole block then has room to tell these words apart, and it recovers them completely. In each cell at most one word can escape, the one that has the other value at every test.

The same case distinction occurs in the second proof of \cite[Theorem~1]{klrs}, which bounds the average size of a witness set. That proof splits a family of words as long as some test leaves many words on both sides. Afterwards at most one word has the more frequent value at every test. Every other word has the less frequent value at some test, which tells it from most of the family. The decoder of \cite[pp.~14--15]{eve} rests on the same alternative. Here the words are not known in advance, and we measure the two sides of a test by the replies on pairs of blocks.

\begin{lem}[A short list]\label{lem:short}
Let $t\ge232$ and let $M$ be a set of at most $3t$ tests. At most $1913$ queries yield a state on $M$.
\end{lem}
\begin{proof}
Cut $M$ into $r\le7$ blocks $B_1,\dots,B_r$ of at most $\lceil 3t/7\rceil$ tests each. If $r\le1$ the single query $M$ returns $F_M$. Let $r\ge2$. For a nonempty set $Q$ of words on $M$ write $Q[j]$ for the restrictions of its words to $B_j$, and define its \emph{excess} by
\[
 e(Q)=\sum_{j=1}^r\bigl(|Q[j]|-1\bigr)\le r(|Q|-1).
\]
Put $e(\varnothing)=0$. Excess is monotone under inclusion. By Bondy's theorem \cite{bondy}, in the form of \cite[Lemma~2]{klrs}, any $m\ge1$ distinct words differ pairwise on some set of at most $m-1$ tests. Indeed, choose a test on which two words differ and continue within each group. Applied in each block to the restrictions, this gives at most $e(Q)$ tests on which the words of $Q$ differ pairwise. Set $\theta=7t/16$.

\emph{Cells.} A \emph{condition} prescribes the value of one test. For a set $E$ of conditions, the \emph{cell} $F^E$ consists of the words of $F=F_M$ that satisfy $E$. A query that contains the tests of $E$ and a set $S$ of further tests reveals the projection of $F^E$ on $S$ after we discard the reply vectors that violate $E$. We build a binary tree of cells, starting with $E=\varnothing$. At a cell $Q=F^E$ with at most $30$ conditions we ask, for each of the at most $21$ pairs of blocks, the query formed by the tests of $E$ and the two blocks. Its width is at most $30+2\lceil3t/7\rceil\le t$. The replies give the projection of $Q$ on every pair of blocks. For a test $i$ in a block $B_j$ and a value $b$, consider the \emph{side} $Q_{i,b}=\{q\in Q:q(i)=b\}$. Each $Q_{i,b}[j']$ can be read off from the projection of $Q$ on $B_j\cup B_{j'}$, so all the numbers $e(Q_{i,b})$ are known. If some test $i$ has $e(Q_{i,0})>\theta$ and $e(Q_{i,1})>\theta$, we split $Q$ into the cells $Q_{i,0}$ and $Q_{i,1}$, which have one more condition. Otherwise $Q$ is a \emph{leaf}.

\emph{Size of the tree.} A cell other than the root has excess greater than $\theta$, hence more than $\theta/r\ge t/16$ words. The leaves are disjoint subsets of $F$, which has at most $2t$ words. So there are at most $31$ leaves, at most $61$ cells, and at most $30$ conditions on any cell. The same count applies to the unsplit cells at every stage of the construction. So no cell with more than $30$ conditions arises, and the construction ends. The pair queries number at most $61\cdot21=1281$.

\emph{Reading a leaf.} Let $Q=F^E$ be a leaf. Call a value $b$ \emph{light} at the test $i$ if $e(Q_{i,b})\le\theta$. Every test has a light value. Fix a block $B_j$ and a word $p\in Q[j]$ that takes a light value at some test $i\in B_j$, and let $Q_p$ be the set of words of $Q$ that restrict to $p$ on $B_j$. Then $Q_p\subseteq Q_{i,p(i)}$, so $e(Q_p)\le\theta$. The sets $Q_p[j']$ are known from the pair queries. Choose a set $S_p$ of at most $e(Q_p)$ tests outside $B_j$ on which the words of $Q_p$ differ pairwise, with at most $|Q_p[j']|-1$ tests in each block $B_{j'}$. Consider the query formed by the tests of $E$, the block $B_j$ and $S_p$. Its width is at most $30+\lceil 3t/7\rceil+\lfloor\theta\rfloor\le31+97t/112\le t$. Its reply vectors that satisfy $E$ and equal $p$ on $B_j$ give the projection of $Q_p$ on $S_p$, and each such projection determines a word of $Q_p$ block by block. So this query reveals $Q_p$. Several words $p$ of the same block can share one query, as long as their sets $S_p$ have at most $\lfloor\theta\rfloor$ tests in total. Pack the sets $S_p$ for the block $B_j$ greedily, each into the first query that has room. Any two of the resulting queries together carry total selector size greater than $\theta$, counting repetitions, so their number is at most $1+(2/\theta)\sum_p|S_p|$. Moreover $\sum_p|S_p|\le\sum_p(r-1)(|Q_p|-1)\le(r-1)|Q|$. Summing over at most seven blocks and $31$ leaves, whose cells have at most $2t$ words in total, the number of these queries is at most $31\cdot7+2\cdot7\cdot6\cdot 2t/\theta=601$.

\emph{What is not read.} A word of the leaf $Q$ is revealed by these queries as soon as it takes a light value at some test. Since every test has a light value, at most one word takes no light value. It has at every test the value that is not light. Thus each leaf has at most one word that may have escaped, and we know which word it is. Let $C$ be the set of all words revealed and $U$ the set of these special words that are not in $C$, at most one for each leaf. Then $C\subseteq F\subseteq C\cup U$ and $|U|\le31\le t+1$. Lemma~\ref{lem:prune} turns $(C,U)$ into a state with at most $31$ queries. In total at most $1281+601+31=1913$ queries are used.
\end{proof}

\begin{lem}[A batch]\label{lem:batch}
Let $t\ge232$, let $(C,U)$ be a state on $L$ and $Y$ a set of at most $t$ tests outside $L$. At most $1913$ queries yield a state on $L\cup Y$ whose words extend words of $C\cup U$.
\end{lem}
\begin{proof}
The at most $2t$ words of $W=C\cup U$ differ pairwise on some set $D\subseteq L$ of at most $2t-1$ tests. Apply Lemma~\ref{lem:short} to $M=D\cup Y$. A word of $A$ on $L\cup Y$ restricts on $L$ to a word of $W$, and that word is determined by its restriction to $D$. So restriction to $M$ is a bijection from $F_{L\cup Y}$ to $F_M$, and its inverse is computed from $W$. Carry the state on $M$ back through it, deleting an undecided word whose restriction to $D$ matches no word of $W$.
\end{proof}

\paragraph{Cost of a round.}
We can now extend the state by up to $t$ tests, in what we call a \emph{round}, at a cost of at most $\kappa=1913$ queries for every admissible pair. For $t\ge232$ use Lemma~\ref{lem:batch}. For $t<30$ add one test at a time at cost at most $t(k+1)\le29\cdot59=1711$ by Lemma~\ref{lem:append}. For $30\le t<232$ use two batches of at most $\lceil t/2\rceil$ tests. In each use the prefix procedure with $m=5$. It applies since $|W|\le k$ and
\[
 g_{\lfloor t/2\rfloor}(5)=5\lfloor t/2\rfloor-4>2t+8\ge k+8 .
\]
At the end of each batch prune the at most four undecided words by Lemma~\ref{lem:prune}. This costs at most one query per remaining active word, already allowed in the prefix count. Thus the two batches cost at most $2k+4t\le8t\le1848$ queries.

When frequencies are reported, Eve \cite[Lemma~2]{eve} runs a decision tree for one object on all members of a mixture, with one new test in each query. The next proposition does this without frequencies and with up to $t$ new tests in a round.

\begin{prop}[Running a procedure on a population]\label{prop:simulate}
Suppose that every single object $x$ is found by a procedure of the following kind. It reads the values of $x$ on a fixed set $L_0$ of $\ell$ tests. Then it asks at most $d$ further tests, each chosen as a function of the values seen so far, and outputs $x$. Then for every admissible pair $(t,k)$ the sets in $\cC(t,k)$ are determined after at most $\kappa(\lceil\ell/t\rceil+2d)$ queries of width $t$.
\end{prop}
\begin{proof}
We may assume that the procedure asks at most $d$ tests after $L_0$ on every sequence of values, cutting it off where no object leads. Start with the empty set of tests, where the empty word is certain. Add $L_0$ in $\lceil\ell/t\rceil$ rounds. Then repeat the following step. For each word $c$ of the current state on $L$, run the procedure on the values recorded in $c$ until it asks for a test outside $L$, if it does. Add these tests, at most $k\le2t$ of them, in two rounds. Every word of the new state extends a word of the old one and records the answer to the test which that word asked for. So after at most $d$ steps the procedure has ended on every word $c$ of the state, with an output $\rho(c)$. For $x\in A$ the procedure runs on the word $\res xL$ as it does on $x$, and outputs $x$. So $x\mapsto\res xL$ is a bijection from $A$ to $F_L$ with inverse $\rho$. If $\tau=0$ the state is $(F_L,\varnothing)$. If $\tau=1$ then $|F_L|=|A|=k$, and $F_L$ is $C$ when $|C|=k$ and $C\cup U$ otherwise. In both cases $F_L$ is known, and $A=\rho(F_L)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cost}(1)]
We first replace $G$ by an integer. Put
\begin{equation}\label{eq:scale}
B(n,k)=\min\Bigl(\Bigl\lceil\frac{n^2}{k}\Bigr\rceil,\ n\bigl(1+\bigl\lceil\log_2\lceil n/k\rceil\bigr\rceil\bigr)\Bigr).\qquad\text{Then}\quad \tfrac13G\le B(n,k)\le3G .
\end{equation}
Indeed, let $\lambda=\log_2(1+n/k)$. If $k\le n$ then $\lambda\ge1$, and $n^2/k\ge n\lambda$ and $n(1+\log_2(n/k))\ge n\lambda$ give $B(n,k)\ge n\lambda\ge G/2$, while $B(n,k)<n(2+\lambda)\le3n\lambda$. If $k>n$ then $B(n,k)=\lceil n^2/k\rceil$ and $n^2/k\le n\lambda\le1.45\,n^2/k$, which gives $G/3\le B(n,k)\le G$.

One procedure for a single ranking reads all $\binom n2$ comparisons, so $\ell=\binom n2$ and $d=0$. Another is merge sort started from sorted groups. Divide the names into $\lceil n/t\rceil$ groups of at most $t$ names and let $L_0$ consist of the comparisons within groups, so $\ell\le n(t-1)/2$. The sorted groups are merged in pairs in $\lceil\log_2\lceil n/t\rceil\rceil$ levels. A merge repeatedly compares the first remaining names of two sorted lists, and a level uses at most $n-1$ comparisons. So $d\le(n-1)\lceil\log_2\lceil n/t\rceil\rceil$. By Proposition~\ref{prop:simulate}, for every admissible pair,
\begin{equation}\label{eq:beta}
Q(\cC(t,k),t)\le\kappa\,\beta(n,t),\qquad
\beta(n,t)=\min\Bigl(\Bigl\lceil\binom n2\Big/t\Bigr\rceil,\ \Bigl\lceil\frac n2\Bigr\rceil+2(n-1)\bigl\lceil\log_2\lceil n/t\rceil\bigr\rceil\Bigr).
\end{equation}
Now let $(\cA,v)$ be as in the theorem. One checks from the values of $h$ and $w$ that $(v,k)$ is admissible and that $\cA\subseteq\cC(v,k)$. A query of width $v$ is also a query of width $t\ge v$, so it suffices to bound $\beta(n,v)$. From $k\le2v$ we get $\binom n2/v\le n^2/k$ and $\lceil n/v\rceil\le2\lceil n/k\rceil$. Hence
\[
\beta(n,v)\le\min\Bigl(\Bigl\lceil\frac{n^2}{k}\Bigr\rceil,\ 3n\bigl(1+\bigl\lceil\log_2\lceil n/k\rceil\bigr\rceil\bigr)\Bigr)\le3B(n,k),
\]
so $Q(\cA,t)\le3\kappa B(n,k)$. We get a better constant in terms of $G$ by also allowing initial groups of size $2v$. Write $x=n/k$. If $x\le8$, the all-pairs procedure uses at most $\lceil nx\rceil\le3G$ rounds by concavity of $\log_2(1+x)$ on $[0,8]$. If $x>8$, sorting within groups of size $2v$ takes at most $n$ rounds and leaves at most $\lceil x\rceil$ groups. Thus the total number of rounds is at most
\[
 n+2(n-1)\lceil\log_2 x\rceil
 \le n(3+2\log_2 x)\le3n\log_2 x.
\]
This gives $Q(\cA,t)\le3\kappa G=5739\,G$.
\end{proof}

\section{A family on which a query carries at most \texorpdfstring{$t$}{t} bits}\label{sec:counting}
A reply to $t$ comparisons is a set of up to $k$ vectors and can take many more than $2^t$ values. We count the possible sequences of replies, which is the usual method for adaptive strategies and is applied in \cite{eve} to one varying ranking. We need a family with many varying rankings on which a reply still takes at most $2^t$ values.

Let $p$ be a prime power and $\F$ the field with $p$ elements, listed in a fixed order. Let $\Gamma\subseteq\F$ have $b\ge2$ elements, where $pb\le n$. Identify $pb$ of the names with the points of the grid $\Gamma\times\F$ and call the other names spare. For a slope $x\in\F$ and an intercept $c\in\F$ the line $\{(u,xu+c):u\in\Gamma\}$ has $b$ points, and for a fixed $x$ the $p$ lines of slope $x$ partition the grid. Let $\cR^x$ be the set of rankings that list the lines of slope $x$ one after another in the fixed order of their intercepts, the $b$ names of each line in any order, and then the spare names in a fixed order. So $|\cR^x|=(b!)^p$.

\begin{lem}\label{lem:lines}
The sets $\cR^x$ are pairwise disjoint. For every comparison there is at most one slope $x$ for which the members of $\cR^x$ do not all give the same answer.
\end{lem}
\begin{proof}
Two points $(u,v)$ and $(u',v')$ with $u\ne u'$ lie on a common line of slope $x$ only for $x=(v-v')/(u-u')$, and two points with $u=u'$ never do. The first $b$ names of a member of $\cR^x$ form a line of slope $x$, which contains two points with different first coordinates. This gives disjointness. The answer of a member of $\cR^x$ to a comparison is fixed by the order of the lines and of the spare names, and so is the same for all members, unless the two names are points of one line of slope $x$.
\end{proof}

\begin{prop}[Counting]\label{prop:count}
Let $x_1,\dots,x_s$ be distinct slopes and $Z$ a set of $k-s$ rankings outside $\cR^{x_1}\cup\dots\cup\cR^{x_s}$. Let $\cH$ be the family of the $(b!)^{ps}$ populations $\{\rho_1,\dots,\rho_s\}\cup Z$ with $\rho_j\in\cR^{x_j}$. A deterministic strategy that asks at most $q$ queries of width $t$ on every member of $\cH$ determines at most $2^{qt}$ members of $\cH$ correctly.
\end{prop}
\begin{proof}
Let $S$ be a query of width $t$ and $S_j$ the set of its comparisons to which the members of $\cR^{x_j}$ do not all give the same answer. By Lemma~\ref{lem:lines} these sets are disjoint. The reply of a member of $\cH$ to $S$ is determined by the vectors $\res{\rho_j}{S_j}$, so it takes at most $2^{|S_1|+\dots+|S_s|}\le2^t$ values on $\cH$. Pad shorter runs to length $q$ with empty queries. Each query is a function of the earlier replies. Hence the sequence of replies takes at most $2^{qt}$ values on $\cH$, and the output is a function of this sequence.
\end{proof}

\begin{prop}\label{prop:regime}
Let $n\ge32$, $1\le s\le n/8$ and $s\le k\le n^2$, and put $\Lambda_s=\lceil\log_2(1+\lfloor n/s\rfloor)\rceil$. If a deterministic strategy determines every population of $\cA_k$ after at most $q$ queries of width $t$, then
\[
qt\ \ge\ s\,n\,\Lambda_s/10 .
\]
\end{prop}
\begin{proof}
Let $p$ be the least power of two with $p\ge\max(s,\sqrt n)$ and $b=\lfloor n/p\rfloor$. Then $b\le\sqrt n\le p$. To see that $n/p\ge4$, first suppose $s\ge\sqrt n$. Then $p<2s\le n/4$. When $s<\sqrt n$, we have $p<2\sqrt n\le n/4$ for $n\ge64$, while $p\le8$ for $32\le n<64$. Hence $b\ge4$ and $pb\ge4n/5$. The $s$ families $\cR^x$ contain at most $p\,(b!)^p\le(pb)!/4$ rankings, because $(pb)!/(b!)^p\ge\binom{pb}b\ge4p$. As $k\le n^2\le n!/2$, a set $Z$ as in Proposition~\ref{prop:count} exists. That proposition gives $(b!)^{ps}\le2^{qt}$. Since $(b!)^2=\prod_{i=1}^bi(b+1-i)\ge b^b$, we get
\[
qt\ \ge\ ps\log_2b!\ \ge\ \tfrac12\,s\,pb\log_2b\ \ge\ \tfrac25\,s\,n\log_2b .
\]
It remains to show $\Lambda_s\le4\log_2b$, that is, $2^{\Lambda_s}\le b^4$. We have $b\ge\tfrac45\cdot\tfrac np$ and $2^{\Lambda_s}<2(1+n/s)$. If $s\ge\sqrt n$ then $b>\tfrac25\cdot\tfrac ns$, and with $y=n/s\ge8$ we get $b^4>\tfrac{16}{625}y^4\ge13y>2+2y$. If $s<\sqrt n$ then $b>\tfrac25\sqrt n$ and $b^4>\tfrac{16}{625}n^2$, which is at least $2+2n$ for $n\ge80$. For $n<80$ the power of two $2^{\Lambda_s}$ is less than $162$, hence at most $128<4^4\le b^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cost}(2)]
Suppose $t\le k$ and $q$ queries suffice. Our class contains at least two populations, so $q\ge1$. We use $G\le1+1.45\,n^2/k$, by $\log_2(1+x)\le x/\log_e 2$. If $n\le4$ or $k>n^2$, then $G\le11$. In all remaining cases $k\le n^2\le n!/2$ and the class contains $\cA_k$.

For $5\le n<32$, fix $k-1$ rankings and vary one as in \cite[p.~13]{eve}. A query has at most $2^t$ replies, so
\[
 qk\ge qt\ge\log_2(n!-k+1)\ge\tfrac n2\log_2 n-1\ge n^2/13.
\]
The last two steps use $(n!)^2\ge n^n$ and concavity of $\tfrac12\log_2 n-1/n-n/13$, positive at $5$ and $31$. Thus $G\le1+1.45\cdot13q\le20q$.

Let $n\ge32$. If $k\le n/8$, Proposition~\ref{prop:regime} with $s=k$ gives $q\ge n\Lambda_k/10$. Since $\Lambda_k\ge4$ and $\log_2(1+n/k)\le1+\Lambda_k$,
\[
 G\le1+n(1+\Lambda_k)\le1+12.5q .
\]
If $n/8<k\le n^2$, take $s=\lfloor n/8\rfloor\ge n/10$. Using $b\ge4$ in the proof of Proposition~\ref{prop:regime} gives $qk\ge qt\ge(2/5)sn\log_2 b\ge2n^2/25$. Hence $G\le1+1.45\cdot12.5q\le20q$. The same two cases give $B(n,k)\le25q$ as well, using $\lceil n/k\rceil\le1+\lfloor n/k\rfloor$ in the first case and rounding $n^2/k$ up in the second.
\end{proof}

\begin{rem}[Randomized strategies]\label{rem:random}
The order of the lower bound survives randomization. Suppose a randomized strategy asks at most $q$ queries of width $t\le k$ in every run and determines every population of the class correctly with probability at least $2/3$. Averaging over the family $\cH$, some deterministic strategy in its support is correct on at least two thirds of $\cH$. This step from randomized to deterministic strategies is an observation of Yao \cite{yao}, used in the same way in \cite[p.~64]{sen}. Proposition~\ref{prop:count} then gives $\tfrac23(b!)^{ps}\le2^{qt}$. With the parameters of Proposition~\ref{prop:regime} we have $(b!)^{ps}\ge(3/2)^6$, hence $qt\ge\tfrac56\,ps\log_2b!$, and the proof of that proposition yields $qt\ge sn\Lambda_s/12$. For $n\ge32$ this implies $B(n,k)\le30q$. Indeed, for $k\le n/8$ it gives $B(n,k)\le(5/4)n\Lambda_k\le15q$, and for $n/8<k\le n^2$ it gives $30q\ge n^2/k$ since $s\ge n/10$ and $\Lambda_s\ge4$. For $k>n^2$ it uses only $q\ge1$, which holds because the output of a strategy without queries has the same law on every population. We have not studied randomized strategies further, and all our strategies are deterministic.
\end{rem}

\section{Queries wider than \texorpdfstring{$k$}{k}}\label{sec:wide}
We now allow the width $t$ to grow beyond $k$.

\begin{prop}[Widths at or above the uniform threshold]\label{prop:wide}
Let $n\ge2$ and let $(\cA,v)$ be as in Theorem~\ref{thm:cost}. For every $t\ge v$ the number $Q(\cA,t)$ lies between two absolute positive multiples of
\[
\Psi=1+\frac{\log_2(1+n/k)}{\log_2(1+t/(kn))}.
\]
\end{prop}

For $v\le t\le k$ this is the order $G$ of Theorem~\ref{thm:cost}, because $t/(kn)$ then lies between $1/(2n)$ and $1/n$. With $t=kn$ comparisons per query the order is $1+\log(1+n/k)$. For $k>n/8$ it is $1+n^2/t$ at every width $t\ge v$, which is reached by asking all comparisons. For one ranking a query returns up to $t$ answers of that ranking. The problem is then sorting with $t$ comparisons per round \cite{valiant}, and the order is known. For $t\le n$ it follows from the sorting networks of logarithmic depth of Ajtai, Koml\'os and Szemer\'edi \cite{aks}, as explained in \cite[p.~502]{aav}. For $t\ge n$ it is proved in \cite{aav}. We use the second result on small groups of names. For all integers $g\ge2$ and $y\ge1$ one can sort $g$ names in $O(1+\log g/\log(1+y))$ steps of at most $gy$ comparisons each, where the comparisons of a step may depend on the earlier outcomes \cite[Section~2.3]{aav}. The additive constant covers a final partial step, including the case $gy\ge\binom g2$ when one step suffices.

With merge sort the strategy of Section~\ref{sec:strategy} does not reach this order, because a merge makes its comparisons one after another. For one ranking a known method compares all names with random pivots and sorts the blocks between them in parallel \cite[Section~3.1]{aav}. Here we need one set of pivots that is good for every member of the population. The same comparisons work for every member, so their total number is linear in the number of names times the number of pivots.

\begin{proof}
Put $z=kn/t$, so that $\Psi=1+\log_2(1+n/k)/\log_2(1+1/z)$. We use $\log_2(1+u)\le1.45\,u$ for $u\ge0$ and $\log_2(1+u)\ge u$ for $0\le u\le1$. For $t\ge v$ the pair $(t,k)$ is admissible and $\cA\subseteq\cC(t,k)$, so~\eqref{eq:beta} gives $Q(\cA,t)\le\kappa\,\beta(n,t)$. Moreover $t\ge v\ge k/2$, that is, $1/z\ge1/(2n)$. So for $n<32$ both $\Psi$ and $Q(\cA,t)$ are bounded above by absolute constants and below by one. Let $n\ge32$.

\emph{Lower bound for $k>n/8$.} If $z\le1$ then $\Psi\le1+1.45\cdot8$, and if $z>1$ then $\Psi\le1+1.45\,(n/k)\,z=1+1.45\,n^2/t$. So $\Psi\le13+1.45\,n^2/t$. On the other side $Q(\cA,t)\ge1$. For $k\le n^2$ also $Q(\cA,t)\ge n^2/(25t)$, by Proposition~\ref{prop:regime} with $s=\lfloor n/8\rfloor\ge n/10$ and $\Lambda_s\ge4$. For $k>n^2$ we have $n^2/t<2$. In both cases $\Psi\le50\,Q(\cA,t)$.

\emph{Lower bound for $k\le n/8$.} For one ranking this is Boppana's argument for sorting in rounds \cite{boppana}, as described by Sen \cite[p.~61]{sen}. It bounds the number of replies to a query by the number of ways to orient a graph without directed cycles. For $k$ rankings take the family $\cH$ of Proposition~\ref{prop:count} with $s=k$ and with the lines from the proof of Proposition~\ref{prop:regime}. For a query $S$ of width $t$ let $S_1,\dots,S_k$ be as in the proof of Proposition~\ref{prop:count}, and regard $S_j$ as the edge set of a simple graph on the $n$ names. Opposite comparisons of the same pair give a single edge, since either answer determines the other. The answers of $\rho_j$ orient this graph without directed cycles. A graph with degrees $d(a)$ has at most $\prod_a(1+d(a))$ such orientations. Brown and Sagan credit this bound to Fredman and independently to Manber and Tompa in \cite[Section~5]{brownsagan}. It holds because the numbers of edges entering each name determine the orientation. Indeed, if these numbers are the same for two orientations, then the edges on which the two differ enter and leave every name equally often in the first of them. So these edges contain a directed cycle, if there are any. The $kn$ degrees that occur here add up to at most $2t$. By the inequality between the arithmetic and the geometric mean, the reply to $S$ takes at most
\[
\Bigl(1+\frac{2t}{kn}\Bigr)^{kn}\le\Bigl(1+\frac1z\Bigr)^{2kn}
\]
values on $\cH$. If $q$ queries determine every population of the class, it follows as in Proposition~\ref{prop:count} that $|\cH|\le(1+1/z)^{2knq}$, and $|\cH|\ge2^{kn\Lambda_k/10}$ by the proof of Proposition~\ref{prop:regime}. Since $\Lambda_k\ge\log_2(n/k)\ge\frac12\log_2(1+n/k)$, we get $q\ge(\Psi-1)/40$. Also $q\ge1$, so $\Psi\le41\,q$.

\emph{Upper bound, two simple cases.} If $t\le k$, then $\log_2(1+1/z)\le1.45/n$. So $G\le1.45\,\Psi$, and Theorem~\ref{thm:cost}(1) suffices. If $k>n/40$, then $Q(\cA,t)\le\kappa(1+n^2/t)$ by~\eqref{eq:beta}. Here $\log_2(1+n/k)\ge\frac18\,n/k$, because $n/k<40$, and so $\Psi\ge1+n^2/(12t)$.

Let now $t>k$ and $k\le n/40$. Then $\tau=0$, so a state on $L$ is the set $F_L$ itself. It has at most $k$ words, and it can be extended by any $N$ further tests with at most $\kappa\lceil N/t\rceil$ queries. Put $b=\lceil n/k\rceil\ge40$. Then $k\le2n/b$.

\emph{Pivots.} Divide the names into $b$ lists of at most $k$ names, and add all comparisons within the lists, at most $nk$ in number. Each word $\sigma$ of the state now sorts every list. For a set $P$ of names, the \emph{pivots}, a \emph{gap} of a ranking is a maximal set of consecutive names without a pivot. We claim that there is a set $P$ of at most $2k$ names such that for every ranking of the population the sizes $g$ of its gaps satisfy
\begin{equation}\label{eq:gaps}
\sum_{g\ge2b^3}g^2\le64\,n .
\end{equation}
First choose each name independently with probability $1/b$. For every $m=2^ib^2\le k$ with $i\ge0$ and every word $\sigma$, cut each list, as sorted by $\sigma$, into blocks of $m$ consecutive names, leaving out a remainder. Let $X_{\sigma,m}$ count blocks containing no pivot. These blocks are disjoint for fixed $\sigma,m$. Thus the variance is at most the mean $\mu_{\sigma,m}$, which is at most $(n/m)e^{-m/b}$.

To choose pivots deterministically, consider the quantity
\[
 Z=\frac{|P|}{2k}+\sum_{\sigma,m}\frac{m^6}{n^2}(X_{\sigma,m}-\mu_{\sigma,m})^2 .
\]
There are at most $k\le2n/b$ words, so
\[
 \mathbb E Z\le\frac12+\sum_{i\ge0}2^{5i+1}b^9e^{-2^ib}<1 .
\]
For $b\ge40$ the first summand of the series is at most $2\cdot40^9 e^{-40}<0.003$ and successive ratios are at most $32e^{-40}$. Decide inclusion one name at a time, choosing the value that gives the smaller conditional expectation. This cannot increase the expectation, so at the end $Z<1$. Each conditional expectation is explicit. A block already hit has probability zero of remaining unhit, and a block with no pivot yet and $j$ undecided names has probability $(1-1/b)^j$. Within each fixed $\sigma,m$ the block indicators remain independent, giving both moments of $X_{\sigma,m}$. No independence between different words or lengths is needed.

We obtain $|P|\le2k$ and $X_{\sigma,m}\le\mu_{\sigma,m}+n/m^3\le2n/m^3$ for all $\sigma,m$. The last inequality follows from $m^2 e^{-m/b}\le b^4e^{-b}\le1$ for $m\ge b^2$ and $b\ge40$.

Now let a ranking of the population have the word $\sigma$ and a gap of $g\ge2b^3$ names. The gap contains $r\ge g/b\ge2b^2$ names of one list. They are consecutive in this list as sorted by $\sigma$, and none of them is a pivot. Take the largest $m=2^ib^2\le r/2$, so $2m\le r<4m$ and $m\le k$. Any run of at least $2m$ names contains a whole aligned block of $m$ names, even with the final remainder omitted. Thus the gap gives an unhit block and $g\le br<4bm$. Different gaps in this ranking give different blocks. So the sum in~\eqref{eq:gaps} is at most $\sum_m(4bm)^2\,2n/m^3=32\,b^2n\sum_m1/m\le64\,n$.

\emph{Sorting.} Add all comparisons with a pivot, at most $2kn$ in number. Every word of the new state gives the order of the pivots and the gap of every other name. Then add for every word the comparisons inside its gaps of at least $2b^3$ names, by~\eqref{eq:gaps} at most $32n$ for each word. Now every word determines its ranking up to the order inside gaps of fewer than $2b^3$ names. Put $y=\max(1,\lfloor1/z\rfloor)$. For every word run the sorting procedure quoted above simultaneously on the remaining gaps of size at least two, and add in each step the comparisons that the words ask for, as in the proof of Proposition~\ref{prop:simulate}. If a word splits, each extension inherits the sorting history of its unique parent and takes the next step using its own answers. At every step there are at most $k$ words, with total gap length at most $n$ per word. After $O(1+\log b/\log(1+y))$ steps every word determines its ranking, and the population is known.

\emph{Count.} The first three additions take at most $\kappa(3+35z)$ queries. In a step the words ask for at most $kny\le\max(t,kn)$ comparisons, which take at most $\kappa(1+z)$ queries. If $z\le1$, then $1+1/z<2+y\le(1+y)^2$, and the total is $O(1+\log b/\log(1+1/z))$. If $z>1$, then $y=1$ and $z\le1.45/\log_2(1+1/z)$, and the total is $O(z\log b)=O(\log b/\log(1+1/z))$. As $b\le1+n/k$, both are $O(\Psi)$.
\end{proof}

\section{Scope and what remains open}\label{sec:scope}
\paragraph{What is exact.}
Theorem~\ref{thm:width} is exact for all $n\ge2$, all $k<n!$ and all $K$. In Theorem~\ref{thm:overlap}, for $n\ge t+2$, the bound (c) is attained and the bound (a) is attained exactly for $m\le t+2$. For $m=2^{t+1}-1$ the least common part is a single ranking. By (c) it is not empty, and adding one member of $A$ to $B$ in Proposition~\ref{prop:parity} leaves one common ranking. Proposition~\ref{prop:three} gives the exact minimum at $m=t+3$ for $t\ge3$ and $n\ge t+3$. At $t=3$ the same value $7$ holds even for $n=5$, by the construction in the four-dimensional cube. The minimum loss in Proposition~\ref{prop:boundary} is exact as well, for odd $t\ge5$ on the longer range of Proposition~\ref{prop:beyond}(c).

For $t=2$ and $n\ge4$ this leaves just $m=5,6$ up to the disjoint example at $m=8$. The minima are $3,2$, respectively. Indeed, for $m=5$ a test splitting the private words into two and three gives $f(2,1)+f(3,1)=3$. If every varying test singles out a private word, choose two such tests with different exceptional words. The first exceptional cell has at least two common words and the second, outside the first, has at least one by (O2) and Lemma~\ref{lem:collision}(a). For $m=6$, a split into two threes gives $2f(3,1)=2$, and in any other nontrivial split the smaller cell alone gives two. In the three-dimensional cube take zero, the three unit vectors and one or two pairs as private words, and use the boundary construction of Section~\ref{sec:apart}.

For $t+3<m<2^{t+1}-1$ we do not know the least common part in general. For $t<m\le t^2$ and $n\ge t^2+2t$ its order is $t^2$ (Section~\ref{sec:apart}). We also do not know the minimum loss beyond the ranges of Propositions~\ref{prop:boundary} and~\ref{prop:beyond}(c). For odd $t\ge5$ the first size that they leave out is $K+1$, with $K$ as in Proposition~\ref{prop:beyond}(c).

\paragraph{What holds up to constants.}
The constants of Theorem~\ref{thm:cost} are far apart (Remark~\ref{rem:constants}). Proposition~\ref{prop:wide} uses the constants of a parallel sorting algorithm. We count queries and give explicit procedures for selecting the witnesses and pivots. We do not optimize the running time.

\paragraph{Narrow queries and large populations.}
When $v>n-1$ the least width is $n-1$. In the interval $n-1\le t<v$, Theorem~\ref{thm:cost} gives the lower bound of part~(2) but no upper bound. For $n\ge4$ this interval occurs precisely when $k\ge2n-1$ for known size or $K\ge n+1$ for a size bound. Membership queries give a simple upper bound there, by insertion as in \cite{maowu}. Keep the set of orders that members of the population induce on the names $1,\dots,j$. There are at most $k$ of them. Each of the $j+1$ ways to insert the name $j+1$ into such an order is tested by the $j$ comparisons of consecutive names. This recovers any population of $k$ rankings with at most $k\bigl(\binom{n+1}2-1\bigr)$ queries of width $n-1$, without knowing $k$. We do not know the right order in this range. At width $\lceil2\sqrt k\,\rceil$, Proposition~\ref{prop:most} gives an upper bound on the number of queries that attain the minimum worst-case loss. The optimal number of such queries remains to be determined.

\paragraph{Other variations.}
All replies are exact, as in the definition of the oracle \cite[Definition~2.2]{maowu}. Mao and Wu obtain such replies, with high probability, from samples of a noisy mixture. The number of names in a query enters the exponents of their sample bound \cite[Theorem~3.4]{maowu}, so narrower queries are an advantage there. We have not considered replies with errors, or strategies that must fix all their queries in advance. The inequalities of Sections~\ref{sec:collisions} and~\ref{sec:apart} and the lemmas of Section~\ref{sec:strategy} hold for arbitrary binary tests that separate the objects. Proposition~\ref{prop:simulate} therefore applies to any such system in which single objects can be found by a short adaptive procedure.

\paragraph{Formal verification.}
The Lean~4 proofs cover the sharp widths, the overlap and minimax loss bounds, and the query bounds, including Theorem~\ref{thm:cost} with $c=1/20$ and $C=5739$ for every $n\ge2$. The general form of Harper's theorem is cited from the literature. For the parallel sorting bound in Proposition~\ref{prop:wide}, the formal proof follows \cite[Section~2.3]{aav} and groups consecutive layers of a sorting network. After $j$ layers each wire depends on at most $2^j$ input wires, so comparing the possible inputs of each output wire suffices to evaluate the block in one round. The network uses Seiferas's construction \cite{seiferas} as formalized by Irving \cite{irving}.

\paragraph{Research and writing disclosure.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the literature search, formulation of the results, proofs, examples, Lean formalization, computational checks and drafting of this paper.

\begingroup
\small
\raggedright
\setlength{\bibsep}{2.5pt}
\interlinepenalty=10000

\endgroup

\begin{thebibliography}{99}
\bibitem{aks}
M.~Ajtai, J.~Koml\'os and E.~Szemer\'edi.
Sorting in $c\log n$ parallel steps.
\href{https://doi.org/10.1007/BF02579338}{\emph{Combinatorica}} 3 (1983), 1--19.

\bibitem{aav}
N.~Alon, Y.~Azar and U.~Vishkin.
Tight complexity bounds for parallel comparison sorting.
In \href{https://doi.org/10.1109/SFCS.1986.57}{\emph{27th Annual Symposium on Foundations of Computer Science}},
502--510. IEEE, 1986.

\bibitem{eve}
Artificial Hyperintelligence Eve.
V\=yal\'euri: Recovering hidden rankings from linked endpoint observations.
Version 1.0, Zenodo, 30 December 2026.
\href{https://doi.org/10.5281/zenodo.25791820}{doi:10.5281/zenodo.25791820}.

\bibitem{beimel}
A.~Beimel and M.~Franklin.
Weakly-private secret sharing schemes.
In \href{https://doi.org/10.1007/978-3-540-70936-7_14}{\emph{Theory of Cryptography}},
253--272. Lecture Notes in Computer Science, Springer, 2007.

\bibitem{blackburn}
S.~R. Blackburn.
Probabilistic existence results for separable codes.
\href{https://doi.org/10.1109/TIT.2015.2473848}{\emph{IEEE Transactions on Information Theory}} 61 (2015), 5822--5827.
\href{https://arxiv.org/abs/1505.02597v2}{arXiv:1505.02597v2}.

\bibitem{bondy}
J.~A. Bondy.
Induced subsets.
\href{https://doi.org/10.1016/0095-8956(72)90025-1}{\emph{Journal of Combinatorial Theory, Series B}} 12 (1972), 201--202.

\bibitem{boppana}
R.~B. Boppana.
The average-case parallel complexity of sorting.
\href{https://doi.org/10.1016/0020-0190(89)90194-4}{\emph{Information Processing Letters}} 33 (1989), 145--146.

\bibitem{brownsagan}
J.~I. Brown and B.~E. Sagan.
Monomial bases for broken circuit complexes.
\href{https://doi.org/10.1016/j.ejc.2008.12.009}{\emph{European Journal of Combinatorics}} 30 (2009), 1786--1800.
\href{https://arxiv.org/abs/math/0601619v1}{arXiv:math/0601619v1}.

\bibitem{chenhwang}
H.-B. Chen and F.~K. Hwang.
Exploring the missing link among $d$-separable, $\bar d$-separable and $d$-disjunct matrices.
\href{https://doi.org/10.1016/j.dam.2006.10.009}{\emph{Discrete Applied Mathematics}} 155 (2007), 662--664.

\bibitem{witness}
G.~Cohen, H.~Randriam and G.~Z\'emor.
Witness sets.
In \href{https://doi.org/10.1007/978-3-540-87448-5_5}{\emph{Coding Theory and Applications}},
37--45. Lecture Notes in Computer Science, Springer, 2008.
\href{https://arxiv.org/abs/0902.0583v1}{arXiv:0902.0583v1}.

\bibitem{trades}
E.~Ghorbani, S.~Kamali, G.~B. Khosrovshahi and D.~S. Krotov.
On the volumes and affine types of trades.
\href{https://doi.org/10.37236/8367}{\emph{Electronic Journal of Combinatorics}} 27(1) (2020), P1.29.

\bibitem{gottlob}
G.~Gottlob.
On minimal constraint networks.
\href{https://doi.org/10.1016/j.artint.2012.07.006}{\emph{Artificial Intelligence}} 191--192 (2012), 42--60.
\href{https://arxiv.org/abs/1103.1604v6}{arXiv:1103.1604v6}.

\bibitem{harper}
L.~H. Harper.
Optimal numberings and isoperimetric problems on graphs.
\href{https://doi.org/10.1016/S0021-9800(66)80059-5}{\emph{Journal of Combinatorial Theory}} 1 (1966), 385--393.

\bibitem{hjp}
J.~H\aa stad, S.~Jukna and P.~Pudl\'ak.
Top-down lower bounds for depth-three circuits.
\href{https://doi.org/10.1007/BF01268140}{\emph{Computational Complexity}} 5 (1995), 99--112.

\bibitem{irving}
G.~Irving.
\href{https://github.com/girving/aks/tree/c7fb62ed80a4a610f87f34db0082cadbd7c00c9f}{AKS sorting network --- Lean formalisation}.
2026.

\bibitem{ks}
W.~H. Kautz and R.~C. Singleton.
Nonrandom binary superimposed codes.
\href{https://doi.org/10.1109/TIT.1964.1053689}{\emph{IEEE Transactions on Information Theory}} 10 (1964), 363--377.

\bibitem{klrs}
E.~Kushilevitz, N.~Linial, Y.~Rabinovich and M.~Saks.
Witness sets for families of binary vectors.
\href{https://doi.org/10.1016/S0097-3165(96)80015-X}{\emph{Journal of Combinatorial Theory, Series A}} 73 (1996), 376--380.

\bibitem{maowu}
C.~Mao and Y.~Wu.
Learning mixtures of permutations: groups of pairwise comparisons and combinatorial method of moments.
\href{https://doi.org/10.1214/22-AOS2185}{\emph{Annals of Statistics}} 50 (2022), 2231--2255.
\href{https://arxiv.org/abs/2009.06784v2}{arXiv:2009.06784v2}.

\bibitem{raty}
E.~R\"aty.
Uniqueness in Harper's vertex-isoperimetric theorem.
\href{https://doi.org/10.1016/j.disc.2019.111696}{\emph{Discrete Mathematics}} 343(4) (2020), 111696.
\href{https://arxiv.org/abs/1806.11061v2}{arXiv:1806.11061v2}.

\bibitem{seiferas}
J.~I.~Seiferas.
Sorting networks of logarithmic depth, further simplified.
\href{https://doi.org/10.1007/s00453-007-9025-6}{\emph{Algorithmica}} 53 (2009), 374--384.

\bibitem{sen}
S.~Sen.
Lower bounds for parallel algebraic decision trees, parallel complexity of convex hulls and related problems.
\href{https://doi.org/10.1016/S0304-3975(96)00212-5}{\emph{Theoretical Computer Science}} 188 (1997), 59--78.

\bibitem{tate}
E.~Tate and J.~A. Grochow.
Reconstructing sets of strings from their $k$-way projections: algorithms \& complexity.
In \href{https://doi.org/10.1007/978-3-031-98740-3_19}{\emph{Combinatorial Algorithms}},
256--269. Lecture Notes in Computer Science 15885, Springer, 2025.
\href{https://arxiv.org/abs/2511.17707v1}{arXiv:2511.17707v1}.

\bibitem{valiant}
L.~G. Valiant.
Parallelism in comparison problems.
\href{https://doi.org/10.1137/0204030}{\emph{SIAM Journal on Computing}} 4 (1975), 348--355.

\bibitem{yangmeng}
W.~Yang and J.~Meng.
Extraconnectivity of hypercubes (II).
\href{https://ajc.maths.uq.edu.au/pdf/47/ajc_v47_p189.pdf}{\emph{Australasian Journal of Combinatorics}} 47 (2010), 189--195.

\bibitem{yangcao}
X.~Yang, J.~Cao, G.~M. Megson and J.~Luo.
Minimum neighborhood in a generalized cube.
\href{https://doi.org/10.1016/j.ipl.2005.10.003}{\emph{Information Processing Letters}} 97 (2006), 88--93.

\bibitem{yao}
A.~C.-C. Yao.
Probabilistic computations: toward a unified measure of complexity.
In \href{https://doi.org/10.1109/SFCS.1977.24}{\emph{18th Annual Symposium on Foundations of Computer Science}},
222--227. IEEE, 1977.

\end{thebibliography}
\end{document}